\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=22mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{153352}
\definecolor{sea}{HTML}{00675F}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={A sharp threshold for the extremal numbers of highly connected Tuza counterexamples},pdfauthor={Xidan Song}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2ex}{1ex}
\newcommand{\topic}[1]{\par\penalty-150\smallskip\noindent{\bfseries\color{sea}#1}\enspace}
\newcommand{\ex}{\operatorname{ex}}

\begin{document}
\newcommand{\mis}{\overline e}
\newcommand{\calA}{\mathcal A}
\begin{center}
{\Large\bfseries\color{ink} A sharp threshold for the extremal numbers\\[4pt]
of highly connected Tuza counterexamples\par}
\vspace{7pt}
{\large Xidan Song\par}
{\small School of Computer Science, Wuhan University\par}
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\qquad ORCID \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}\par}
\end{center}
\begin{abstract}
Let $F_K$ be the $K$-connected extension of the Lu--Pan--Zhang graph used to obtain five subsequential limits for normalized saturation numbers. We study the maximum size of an $F_K$-saturated graph. The least order $n_0(K)$ from which the eventual extremal formula always holds is $(1/56+o(1))K^2$. We give an exact formula for all sufficiently large even $K$ and determine the next asymptotic term for odd $K$. A direct construction gives $n_0(K)>K^2/56$ for every $K\ge9$. For sufficiently large $r=\chi(F_K)-1$ and every $n\ge A_*r^{3/2}$, the extremal number is the larger of two explicit candidates, one involving $\ex(s,C_4)$ for odd $K$. The sufficient constants are absolute and very large. The proof uses eight-vertex exchanges and a weighted stability argument for complete multipartite graphs with two vertices per part. In this range all ties lie within $r+2$ of the threshold, and at most $60\sqrt X$ odd $K\le X$ admit an earlier tie.
\end{abstract}

\section*{From minimum saturation to the maximum}
Tuza asked whether the minimum size of a maximal $F$-free graph, divided by its order, must converge for each fixed graph $F$. Lu, Pan and Zhang \cite{LPZ} gave a counterexample. A subsequent construction \cite{Song} gives graphs of prescribed high connectivity for which this ratio has exactly five subsequential limits. Here we keep that forbidden graph and ask how large a maximal $F$-free graph can be. Its largest size equals the ordinary extremal number, since an edge-maximizing graph is already maximal under edge addition.

The order at which the eventual answer takes over need not be close to the order of the forbidden graph. In our family a construction with fourteen fewer parts sacrifices roughly $7n^2/r^2$ cross edges and recovers about $n/2$ internal edges. These terms balance near $r^2/14$. To locate the last exception one has to exclude other structures, control the contribution of a single four-cycle-free part and account for integer rounding. Even a comparison that gives equality at one order can be misleading, as Appendix F illustrates.

\topic{Guide.}
Sections 1--3 state the main threshold and construct both candidates. Sections 4--18 prove the structural upper bound. Section 19 analyzes the last exception and possible ties. Section 20 records the equality cases. Appendix A treats fixed connectivity. Appendix G gives a multipartite consequence. Appendix H describes the formal lower bound.

\noindent\textbf{MSC 2020.} 05C35, 05C40.\qquad
\textbf{Keywords.} Graph saturation, Tur\'an numbers, stability.
\newpage
\section{The threshold}
Graphs are simple and copies need not be induced. A graph is $F$-saturated if it is $F$-free and every new edge creates $F$. The largest possible size at order $n$ is $\ex(n,F)$. For the graphs $F_K$ in Section 2 write
\[
 t=K-3,\qquad k=\lceil t/2\rceil,\qquad r=k+27,\qquad p=r-14=k+13.
\]
Let $T_j(n)$ be the size of the balanced complete $j$-partite graph. We consider $K\ge9$ throughout. Define
\[
 E(n)=\begin{cases}T_r(n)+1&K\text{ even},\\
 T_r(n-1)+n&K\text{ odd},\end{cases}
 \qquad
 n_0(K)=\min\{N:\ex(n,F_K)=E(n)\text{ for all }n\ge N\}.
\]

\topic{Theorem A.}
As $K\to\infty$,
\[
 \boxed{\displaystyle n_0(K)=(1/56+o(1))K^2.}
\]
For all sufficiently large even $K$, writing $r=28m+j$ with $1\le j\le28$ gives
\[
 n_0(K)=2mp+jm-1.
\]
For odd $K$, with $w=r/14$,
\[
 n_0(K)=pw+(1+o(1))w^{3/2}.
\]
For $r\ge R_*$ and $n\ge A_*r^{3/2}$, Theorem C in Section 19 shows that the second candidate $M(n)$ weakly dominates before $n_0(K)$ and $E(n)$ weakly dominates from that order on. For even $K$ there is exactly one tie.

Appendix A proves finiteness for each fixed $K$. The even formula holds for $r\ge R_*$ as defined in Theorem B. These results concern the largest saturated size. A statement about every intervening size requires a separate construction.

\topic{A lower bound independent of Theorem B.}
In fact $n_0(K)>K^2/56$ for every $K\ge9$. For $K\ge62$ write $r=28m+j$ as above, put $N=2mp+jm-1$ and let $\eta=K\bmod 2$. Then
\[
 \boxed{\displaystyle n_0(K)\ge N+\eta.}
\]
Use the balanced $p$-part join with maximum matchings, of size $J_0(n)$. Section 2's capacity argument works even for part sizes below eight. At $n=N-1,N$ put $u=n-2mp$ and $v=n-(2m-1)r=u+j$. Since $m\ge2$, we have $0\le u<p$ and $0\le v<r$. The numbers of missing edges for $J_0(n)$ and $T_r(n)$ are respectively
\[
 2m(m-1)p+2mu,\qquad (2m-1)(m-1)r+(2m-1)v .
\]
Subtracting gives $J_0(n)-T_r(n)=jm-u$, hence two at $N-1$ and one at $N$. This proves the claim for even $K$. At $N$ at least one part has size $2m+1$. For odd $K$ put $m$ triangles sharing just their centre in that part. Each pair has at most one common neighbour there. The gain is $2m$, whereas $E(N)-T_r(N)=1+\lfloor(N-1)/r\rfloor=2m$. This beats $E(N)$ by one.

Now $N=r^2/14-(28+j)r/28+j(28-j)/28-1\ge r^2/14-2r-1>(2r-51)^2/56$ since $r\ge57$. Also $K\le2r-51$. For $9\le K\le61$ the complete graph on $K+107=|F_K|-1$ points beats $E$ (the relevant balanced graph misses more than one edge), so $n_0(K)\ge K+108>K^2/56$. \hfill$\square$

\newpage
\section{The two candidates}
We recall the extension in \cite{Song}. Start with the graph $H$ of Lu, Pan and Zhang \cite{LPZ}. Take disjoint cliques $A,B,C,D,S$ of orders $28,28,23,22,10$. Fix $a_0\in X\subset A$ and $b_0\in Y\subset B$ with $|X|=|Y|=3$. Split $S=U\sqcup V\sqcup\{z\}$ with $|U|=5$, $|V|=4$. Add $a_0b_0$ and all edges from $S$ to $X\cup Y$, from $U$ to $C$ and from $V$ to $D$. Put $C^*=C\cup U$, $D^*=D\cup V$.

Join $H$ to a clique $Z$ of order $t$ and delete a maximum matching of $Z$. Call the deleted edges pairs. If $t$ is odd, also delete $z_*c_0$ for the unpaired point $z_*$ and a fixed $c_0\in C$. This defines $F_K$, abbreviated $F$. Note that $t$ and $K$ have opposite parity. The clique on $A$ and one representative of each pair, with the singleton if present, shows $\chi(F)\ge r+1$. Section 3 gives equality.

\topic{Connectivity.}
Deleting $Z\cup X$ separates $A\setminus X$. Conversely, delete at most $t+2$ vertices. If $Z$ disappears, at most two old points are gone. Each of $A,B,C,D$ still reaches the surviving clique in $S$ via $X,Y,U,V$, respectively. If only points of $Z$ survive, they induce a clique minus a matching on at least 109 points. Otherwise the two sides are completely joined except possibly for $z_*c_0$. If each side has at least two points this suffices. If one side is a singleton, the other has at least 108 points. On that side the exceptional endpoint, if present, has a surviving neighbour there, in $C$ or in $Z$. Hence $\kappa(F)=K$.

\topic{A competing construction.}
Write $f(s)=\binom{s}{2}-\lfloor s/2\rfloor$, and define
\[
 f_*(s)=\begin{cases} f(s)&K\text{ even},\\
 \binom{s}{2}-\ex(s,C_4)&K\text{ odd}.\end{cases}
\]
For $n\ge8p$ define the second candidate
\begin{equation}\label{M}
 M(n)=\binom n2-
 \min_{\substack{s_1+\cdots+s_p=n\\s_i\ge8}}
 \left(f_*(s_1)+\sum_{i=2}^p f(s_i)\right).
\end{equation}
Use all cross edges. Put a maximum matching in each ordinary part and a graph attaining the indicated value in the first part. The missing edges of $F[A\cup Z]$ form a matching. Thus at most two of these roles fit in a matching part, and at most three in a $C_4$-free part. Since $2p=2k+26$ and $|A\cup Z|=28+t$, the total capacity is insufficient in both cases. This proves $\ex(n,F)\ge M(n)$. For fixed $s_1$ the other sizes can be balanced, since $f(s+1)-f(s)=2\lfloor s/2\rfloor$. For even $K$ all $p$ sizes can be balanced.

\topic{Theorem B.}
Put $A_*=10^{2\cdot10^{10}}$ and $R_*=10^{5\cdot10^{10}}$. For $r\ge R_*$ and every $n\ge A_*r^{3/2}$,
\[
 \boxed{\displaystyle \ex(n,F_K)=\max\{E(n),M(n)\}.}
\]
For $r\ge10^{2\cdot10^{12}}$ the simpler condition $n\ge r^{1.51}$ suffices, since $r^{1/100}\ge A_*$. For $n\ge\gamma r^2$ with $\gamma>0$, take $K\ge2\lceil\max(R_*,(A_*/\gamma)^2)\rceil-52$, since $r=\lfloor(K+52)/2\rfloor$.
\topic{Outline.}
Exchanges give matching cells. We select pairs and reweight common neighbours, penalizing only the excess over a fixed weight. Path packings control the cost of the selections. We do not claim optimality of $3/2$.
\newpage
\section*{Related work and proof strategy}
\topic{The second construction.}
Let $Q_p^+=K_{2,\ldots,2}$ have $p+1$ parts and let $Q_p^-$ be obtained by deleting one vertex. Pairing the points of $A$ and using the designated pairs in $Z$ shows that $F[A\cup Z]$ contains $Q_p^+$ for odd $K$ and $Q_p^-$ for even $K$. Extra edges within pairs are harmless. Thus a lower construction for the relevant multipartite problem also works for $F$. The reverse implication fails in general. For instance the multipartite graph itself has too few vertices to contain $F$.

For fixed $p$ and sufficiently large order, the theorem of Erd\H{o}s and Simonovits \cite[p.~276]{ES} already gives the two types of joins used in $M$. In the singleton case the extremal value for all orders is known \cite[Theorem 3.2.5]{Gupta}, \cite[Theorem 3.4]{DG}. Appendix G gives a proof with equality cases and spells out the uniform sufficient range resulting from our argument for the all-pairs case. We make no priority claim for the fixed-parameter constructions or the singleton formula.

\topic{Two different parameters.}
The chromatic number controls the eventual answer for $F$ through an $r$-part partition. In the competing construction it is the order of a clique with a matching removed that dictates the number of parts. The issues here are exactness for $F$ when the parameters grow, the change between the two partitions and the final order of strict dominance. For comparison, see Nikiforov \cite{Nik} on stability for large forbidden subgraphs and Xu \cite{Xu} on approximating extremal numbers by balanced products. Approximation alone leaves the sign of a bounded difference undetermined.

\topic{Why weights enter.}
After extracting large cells we have to choose pairs that are joined to one another while preserving enough of a residual graph. Different vertices survive with different probabilities. We compensate by inverse weighting and penalize weight above a prescribed level. There is a useful comparison with the quadratic functional in the proof of Caro and Yuster \cite[Theorem 1]{CY}. On the complement graph take their independence parameter to be one and evaluate their functional at $2x$, with $0\le x_v\le1/2$. In the notation of Section 10 this gives
\[
 \tfrac12 F_{\rm CY}(2x)=P(x)-Q(x)\le\tfrac12\alpha_1(\overline G)
 \le d+\tfrac12
\]
when $G$ contains no $Q_d^+$. The last bound follows by pairing up the nonedges in a dissociation set. We need a bound close to $d$ together with large disjoint sets in near equality. Our penalty $C\sum_v(x_v-l)_+^2$ vanishes at the starting weight $l$. It need not dominate $Q(x)$ or be dominated by it. Sections 10--12 prove the estimate and its stability statement directly.

\topic{Organization of the upper bound.}
The exchanges in Sections 5--8 first restrict the number of unassigned points. Sections 9--13 recover the missing parts. The completion arguments in Sections 14--18 then show why the two forms of the construction exhaust equality.
\newpage
\section{Placing the forbidden graph}\label{roles}
A colour denotes a host part. Extra edges are harmless. Call the points of $A\setminus X,B\setminus Y,C$ ordinary in $A,B,C^*$ respectively. Each has no neighbour in the other two of these three cliques.

\topic{Twenty-eight or twenty-seven colours.}
With 28 colours use each colour once in each of $A,B,C^*$. A designated colour may contain just three ordinary roles. With 27 colours, for each of the three cliques either remove one ordinary role or repeat a specified colour on an ordinary pair, using every colour once otherwise. In the latter case the pair needs an internal edge. Different cliques may repeat the same colour. The role $c_0$ may be prescribed in an ordinary slot of $C$.

For either construction choose 26 colours for $D^*$, avoiding the designated colour in the first case. Choose distinct colours for $X,Y,U,V,z$ from these 26, avoiding the at most three repeated colours. Fill the remaining slots by bijections in the four cliques. This respects the bridge and all the joins. At most eight roles are used in a colour. For a proper 28-colouring with at most four roles per colour, put $z$ in a colour not used by $D^*$ and place $X,Y,U,V$ in distinct colours used by $D^*$. Together with $k$ separate colours for $Z$ this embeds $F$ in $K_{r+1}(4)$, the complete $(r+1)$-partite graph with four points per part.

\topic{Fourteen parts with matchings.}
Place one pair from each of $A,B,C^*$ in each of 14 parts. Start the ordering of the three cliques with $X,Y,U$ respectively, using consecutive pairs of slots starting at parts 1, 3 and 5 respectively and wrapping around. Put one pair of $D^*$ in every part except part 10, starting with $V$ in parts 8 and 9. Use part 10 for $z$. Distinct matching edges in each part suffice, since the special sets use disjoint collections of parts. Use a spare vertex for $z$. This places $H$.

\topic{Realizing $E$.}
For odd $t$, add one internal edge to a balanced $r$-partite graph. If $Z$ uses fewer than $k$ parts then three of its vertices share a part and require two edges. Otherwise at most 27 parts avoid $Z$. Each of $A,B$ needs a separate internal edge, either within that clique or to $Z$.

For even $t$, take a balanced $r$-partite graph on $n-1$ vertices. Put a triangle inside one part and add a point joined to all old vertices except two triangle points. The enlarged part contains neither a four-cycle nor three disjoint edges. If at least $k$ other parts meet $Z$, then $A,B,C^*$ each need two points in the enlarged part. If precisely $k-1$ do, at least two points of $Z$ and one point of each of the three cliques there force a $K_{2,3}$. Otherwise four points of $Z$ there force a four-cycle. This proves avoidance and the lower bound $E(n)$ in the stated range.

\section{Reduction to a degree condition}\label{prune}
A dissociation set induces maximum degree at most one. In $\overline G$ such a set induces in $G$ a clique with at most a matching deleted. For $F$-free $G$ its size is at most $2r+56$. In fact $\overline F$ has a matching missing at most one vertex. Match $S$ to five ordinary points each of $A,B$, match the remaining 23-point sets across avoiding $a_0b_0$, and match $C\setminus\{c_0\}$ to $D$. Use the pairs of $Z$ and $z_*c_0$ if present. This proves the bound since $|F|=111+t\le2r+57$. On $|F|$ selected points map all missing edges into this matching of $\overline F$ and complete the bijection arbitrarily.

\topic{A coarse bound.}
We use a weak form of known estimates \cite{CH,Kogan,CY}. A graph on $m$ vertices with average degree $\bar d$ has a dissociation set of size at least $2m/(\bar d+4)$. Delete a maximum-degree vertex whenever its degree is at least $\bar d+2$, recomputing the average. The potential $m^2/(2e+4m)$ does not decrease. The denominator drops by a fraction at least $2/m$, the numerator by less. At termination partition the remaining graph into $\lceil(\Delta+1)/2\rceil$ classes minimizing the sum of internal edges, with $\Delta$ its current maximum degree. Every vertex has at most one neighbour in its class, since otherwise moving it to some class with at most one neighbour decreases the sum. The largest class has size at least $2m/(\Delta+2)>2m/(\bar d+4)$ at the final order.

Put $J(m)=\max(E(m),M(m))$. Applying this bound to the complement and using $T_r(m)\ge(1-1/r)m^2/2-r/8$ gives
\[
 e(G)-J(m)\le14m^2/r^2+3m/2+r/8 .
\]
At the orders used below ($m\ge8r+2$), each candidate can be extended by adding a point to a smallest base part, using all cross edges. If a special part of \eqref{M} is enlarged, its old graph gives a lower bound for the new internal maximum. For odd $K$ the extra point of the $E$ construction adds one further incident edge to the new base point when the latter is kept outside the triangle. Consequently
\[
 J(m)-J(m-1)\ge m-1-(m-1)/p.
\]

\topic{Pruning.}
Assume $r\ge R_*$ and put $\Lambda=10^4\sqrt r/A_*$. Start at order $N\ge A_*r^{3/2}$ with positive excess over $J$. At order $m$ delete any vertex missing more than $(1+\Lambda /r)m/r$ points, counting itself. While $m\ge N/2$, each deletion gains in excess more than
\[
 \Lambda m/r^2-1-14m/(pr)\ge \Lambda m/(2r^2).
\]
Reaching $\lfloor N/2\rfloor$ would gain at least $\Lambda N^2/(10r^2)$, exceeding $14N^2/(4r^2)+3N/4+r/8$. Relabel the stopping order $n$. We also allow equality in the structural argument.
\begin{equation}\label{min}
 b=n/r,\quad B=(1+\Lambda /r)b,\quad
 n\ge N/2,\quad e(G)\ge J(n),\quad |V(G)\setminus N(v)|\le B.
\end{equation}
We use $\Lambda\ge10^{10000}$, $b\ge r/\Lambda=A_*^2\Lambda/10^8\ge10^{3013}\cdot 10^{2\cdot10^{10}}\Lambda$, $n\le\Lambda b^2$ and $B/b\le1+10^{-5000}$. These follow by substitution. In particular $\Lambda N/r^2\ge10^4$ and $r/\Lambda^2=A_*^2/10^8$. Decimal powers are exact.

\section{Simultaneous exchanges}\label{exchange}
Choose a maximum dissociation set $Q$ in $\overline G$, of size $s\le2r+56$. Call its points anchors. No outside vertex sees all anchors, and at most $s$ outside vertices miss just one. Indeed two missing only the same anchor could replace it. Let $Y$ consist of the outside vertices missing at least three. Here and below $B$ in degree estimates denotes the bound in \eqref{min}. Counting missed incidences gives
\[
 2(n-s)-s+|Y|\le sB,\qquad sB-2n\le3\Lambda b,\qquad |Y|\le12\Lambda b,
\]
using $s\le3r\le3\Lambda b$. For an anchor pair $e=xy$ put
\[
 C_e=\{v\in V(G)\setminus Q: Q\setminus N_G(v)=\{x,y\}\}.
\]
Anchors themselves are excluded even when they miss a mate as well as themselves. Write $m_e=|C_e|$, $w_x=\sum_{e\ni x}m_e$. Then
\begin{equation}\label{def}
 w_x\le B,\qquad \sum_{x\in Q}(B-w_x)\le40\Lambda b.
\end{equation}
Indeed the cells cover all but $18\Lambda b$ vertices. The internal maximum degree of each cell is at most one, since a two-edge path could replace its two anchors.

\topic{An exchange estimate.}
Write $P_e$ for the union of the other cells sharing one anchor with $e$, and $d_e(v)=|N(v)\cap C_e|$. We claim
\begin{equation}\label{charge}
 \sum_{e:m_e\ge2}\ \sum_{v\in P_e}
 \frac{d_e(v)(d_e(v)-1)}{m_e}\le400\Lambda b^2.
\end{equation}
Independently for each such $e$, with probability $m_e/(100B)$ propose to replace its two anchors by a uniform pair of distinct cell members. Reject every proposal sharing an anchor with another proposal or having a missing edge to the proposed vertices of another. Conflicts are tested against all proposals before any are rejected. Perform all remaining replacements simultaneously. The resulting $Q'$ is again a maximum dissociation set in the complement. Missing edges within the new pairs are permitted.

Fix $v\in C_{xz}$ and $e=xy$, $z\ne y$. When $d_e(v)\ge2$, condition on a proposal for $e$ both of whose points see $v$. Smaller degrees give zero in \eqref{charge}. Require that no other proposal touch $x,y,z$ or use a point missed by $v$ or by either proposed point. The other proposal variables retain their product distribution. By a union bound the conditional probability is at least $1-3/100-6/100$. Indeed each anchor contributes at most $1/100$ by \eqref{def}, and a particular point is proposed with probability at most $2/(100B)$. Then $xy$ survives, $v$ is unselected and $z$ stays. Thus $v$ is outside $Q'$ and misses just $z$ there.

For fixed $v$ these events for different incident cells are disjoint, since no other proposal may use either of its two anchors. The expected number of single misses is at most $s$. Summing the event probabilities, each at least
\[
 \frac{.91}{100B}\frac{d_e(v)(d_e(v)-1)}{m_e-1},
\]
bounds the left side of \eqref{charge} by $100Bs/.91$, since $1/m_e\le 1/(m_e-1)$. This counts exchanges across all cell sizes at once.

\section{Large cells and the remaining rows}\label{rows}
For cells with $m_e\ge5$ put
\[
 L=\sum_{m_e\ge5}m_e|P_e|,\qquad
 D=\sum_{m_e\ge5}\sum_{v\in P_e}d_e(v).
\]
By $d\le1+\sqrt{d(d-1)}$, Cauchy--Schwarz and \eqref{charge},
\[
 D\le L/5+20\sqrt \Lambda  b\sqrt L.
\]
On the other hand each member of $C_e$ misses at least $m_e-1$ points of its own cell, counting itself. Therefore
\[
 D\ge L-\sum_{m_e\ge5}m_e(B+1-m_e)\ge L/2-22\Lambda b^2.
\]
For the last step use $|P_e|=w_x+w_y-2m_e$ to write
\[
 \sum_{m_e\ge5}m_e(B+1-m_e)
 =L/2+\sum_{m_e\ge5}m_e+
 \tfrac12\sum_{\substack{e=xy\\m_e\ge5}}m_e(2B-w_x-w_y).
\]
The last two terms total at most $n+\frac12\sum_x w_x(B-w_x)\le22\Lambda b^2$ by \eqref{def}. Thus $3L/10\le20\sqrt \Lambda  b\sqrt L+22\Lambda b^2$, giving
\[
 L\le4900\Lambda b^2,\qquad \sum_{m_e\ge5}m_e(B-m_e)\le2500\Lambda b^2.
\]
Call a cell large if $m_e\ge .99b$. Its pair of anchors is disjoint from the pairs of the other large cells since $2(.99b)>B$. No adjacency assumption on the two anchors is used. We have proved
\begin{equation}\label{big}
 \sum_{\text{large }e}(B-m_e)\le2600\Lambda b,\qquad
 \sum_{5\le m_e<.99b}m_e\le250000\Lambda b.
\end{equation}

Let $U_0$ be the anchors not covered by large pairs. The cells outside the large ones but incident to covered anchors have total size at most $5200\Lambda b$ by \eqref{big}. Keep the cells of size at most four supported on $U_0$. Call their vertices small-cell vertices. Let $W_x$ be their row at $x$, the set of all these vertices whose pair contains $x$. Put $l=\frac12\sum_{x\in U_0}|W_x|$. Then
\[
 \Delta_0=\sum_{x\in U_0}(B-|W_x|)\le520000\Lambda b,\qquad
 2l=B|U_0|-\Delta_0.
\]
Indeed \eqref{def} gives the initial deficit and each discarded vertex adds at most two. At most $260000\Lambda b$ points lie outside the large and retained small cells.

If $|U_0|<b/8$ then $|W_x|\le4|U_0|\le b/2$, so $|U_0|\le1040000\Lambda $ and $l\le530000\Lambda b$. Otherwise $l\ge b^2/20$. We exclude the latter case by two alternative eight-for-seven exchanges. Incoming points see all retained anchors, so it suffices to verify that among themselves they miss at most a matching.

\section{Repeated pairs of labels}\label{six}
Suppose $u=|U_0|\ge b/8$. We use $u\le3\Lambda b$, $B\le1.01b$ and $b\ge10^{50}\Lambda$. In particular
\[
 u\le3\cdot10^{-50}b^2,\qquad
 \Delta_0\le10^{-40}ub,\qquad l\ge.499ub.
\]
Each point $e\in C_{xv}$ under consideration belongs to two rows $W_x,W_v$. Call $v$ its label in row $x$. Put $d_x(e)=|W_x\cap N(e)|$. Call an incidence $(x,e)$ dense if $d_x(e)\ge B-10^{-8}b$. Put $H_0=10^{20}$.

\topic{Many dense incidences.}
Suppose at least $.01ub$ incidences are dense. In each row $x$, for each label $v$ with such an incidence, choose one dense representative $e(x,v)$. If $h_x$ is their number, $\sum h_x\ge ub/400$ by multiplicity four. Record $(x,v_1,v_2)$ whenever the two representatives are adjacent. The number of records is at least
\[
 \sum_x h_x(h_x-10^{-8}b)\ge 6\cdot10^{-6}ub^2
\]
by Cauchy--Schwarz. Remove records whose ordered pair of labels occurs in at most $H_0$ rows. This loses at most $H_0 u^2$. Fix a row $x$ with $P\ge10^{-6}b^2$ surviving records.

Draw one of these records uniformly. Choose a different row $y$ uniformly among the at least $H_0$ alternatives recording the same label pair. Set $e_i=e(x,v_i)$, $f_i=e(y,v_i)$ for $i=1,2$. Repeat independently with the same $x$, using $v_3,v_4,z$ and $e_3,e_4,f_3,f_4$. We allow the missing pairs $e_if_i$, each joining the two points with a common label. Within a draw the two required edges $e_1e_2,f_1f_2$ hold. For $e_1f_2$ to be missing there are at most $2B^2$ choices of the record and $y$. Indeed $e_1$ fixes $v_1$, and the missed point $f_2$ fixes $y,v_2$ up to orientation. This costs probability at most $2B^2/(PH_0)$, likewise for the other three tests within draws.

\topic{Between draws.}
The probability of a prescribed value of $v_i$ or $e_i$ is at most $B/P$. For $y,z$ it is at most $1/H_0$, and for $f_i$ at most $2B/(PH_0)$ by the two orientations. Thus the chance of any of the nine inter-draw label collisions is at most $9(B/P+1/H_0)$. Labels within one draw are distinct, including $x$. Each of the four inter-draw $e_i e_j$ tests fails with probability at most $10^{-8}b B/P$ by density. Each of the twelve other inter-draw tests costs at most $2B^2/(PH_0)$. The total failure probability, including the within-draw tests, is less than $.1$. Thus eight points in distinct cells can replace the seven anchors $x,y,z,v_1,\ldots,v_4$, a contradiction.

\section{Drawing two points from a common list}\label{eight}
There are now fewer than $.01ub$ dense incidences. For $e\in C_{xv}$,
\[
 d_x(e)+d_v(e)\ge |W_x|+|W_v|-4-B.
\]
Thus the total number of ordered row edges is at least $(B-4)l-B\Delta_0\ge.48ub^2$. Remove incidences $(x,e)$ with $d_v(e)<10^{-9}b$. Each is dense unless $B-|W_x|$ or $B-|W_v|$ exceeds $10^{-9}b$. These exceptional rows account for at most $2B\Delta_0/(10^{-9}b)$ incidences counting both orientations. Each removed incidence costs at most $2B$ ordered edges. Hence some row $x$ retains at least $.4b^2$ ordered edges.

For each retained point $e\in C_{xv}$ choose $m_0=\lfloor10^{-10}b\rfloor$ different labels $y\ne x$ for which $e$ sees a point $f(e,y)\in C_{vy}$. Use the original row $W_v$. This is possible since $(10^{-9}b-4)/4\ge m_0$. Fix one such point per choice. Write $L_y$ for the list of $e$ choosing $y$. Discard lists of size below $H_0$, losing at most $uH_0$ incidences. The remaining total size $S$ satisfies $.3bm_0\le S\le Bm_0$, as there were at least $.4b^2/B$ starting points.

\topic{A four-link test.}
Draw $y$ with probability $|L_y|/S$, then $e_1,e_2$ independently and uniformly in $L_y$. Repeat independently with $z$ and $e_3,e_4$. Put $f_i=f(e_i,y)$ in the first draw and use $z$ in the second. The four links from $e_1,e_2$ to $e_3,e_4$ all hold with probability at least $.3^4$. Indeed an individual link has probability at least
\[
 (.4b^2m_0^2-2uH_0 Bm_0)/(Bm_0)^2\ge .3,
\]
by counting ordered links between list incidences before and after discards. Given $y,z$ let $q$ be the link density. The expected fraction of common neighbours in $L_z$ of two draws in $L_y$ is at least $q^2$ by Cauchy--Schwarz. Squaring and averaging gives at least $q^4$ for four links. Average over $y,z$ and use convexity.

\topic{Avoiding collisions.}
Write $e_i\in C_{xv_i}$. We allow the missing pairs $e_1e_2,e_3e_4,f_1f_2,f_3f_4$. The edges $e_if_i$ are prescribed. We estimate all other failures under the original sampling law, before conditioning on the four links.

\begin{itemize}
\item Within a draw the labels $v_1,v_2$ coincide with probability at most $4/H_0$, and similarly for $v_3,v_4$. Each differs from its own terminal and $x$. For the nine comparisons between draws each collision has probability at most $(4m_0+B)/S$, since a label belongs to at most four starting points and each terminal list has size at most $B$.
\item Within a draw the probability of a missing $e_1 f_2$ is at most $8B^2/(SH_0)$. Indeed $e_1$ has at most $B$ choices and $f_2$ at most $B$. The latter fixes $v_2,y$ up to orientation, with at most four choices for $e_2$. A specified $(y,e_1,e_2)$ has probability $1/(S|L_y|)$. This argument covers four tests by symmetry.
\item Each specified $f_i$ has marginal probability at most $8/S$, again using two orientations and multiplicity four. The twelve inter-draw tests involving an $f_i$ thus each cost at most $8B/S$ by independence.
\end{itemize}
The total cost is at most
\[
 8/H_0+9(4m_0+B)/S+32B^2/(SH_0)+96B/S<10^{-5},
\]
since $m_0\ge 5\cdot10^{-11}b$. This is less than $.3^4$. Some outcome therefore gives eight points in distinct cells missing at most a matching. They replace the seven anchors $x,y,z,v_1,\ldots,v_4$, a contradiction.

\topic{Conclusion.}
Section 6 now gives at most $10^6\Lambda b$ vertices outside the large cells, with total large-cell deficit at most $2600\Lambda b$. The two arguments require only that $u/b^2$ and the relative deficit be sufficiently small. In particular they allow $b$ to be a sufficiently large constant multiple of $\Lambda$.

\section{The residual problem}\label{dich}
For finitely many independent variables let finitely many bad events have probabilities at most $p_i$ and join events sharing a variable. If $p_i\le z_i\prod_{j\sim i}(1-z_j)$ with $0\le z_i<1$, avoiding them all has positive probability. Conditioning on avoidance inflates the probability of any event by at most $\prod(1-z_j)^{-1}$ over bad events touching its variables. Indeed by induction the conditional probability of a bad event given avoidance of any subfamily excluding it is at most $z_i$. Condition first on nonneighbours, which leave its probability unchanged. The denominator for avoiding the neighbours is bounded below by induction and the chain rule. For an arbitrary event first avoid the events on disjoint variables, then use the same denominator bound on the rest. Multiplication gives both assertions.

\topic{Lists.}
Suppose each group member misses at most $\epsilon b$ vertices outside its group. Give at most eight roles per group lists of size at least $l$ inside that group. Take integer $l$ (rounding list bounds down as needed), trim to length $l$, draw independently and forbid each specified collision or cross nonedge. Each variable touches at most $l(8\epsilon b+7)$ events of probability $l^{-2}$. Taking $z_i=2/l^2$ works if $4(8\epsilon b+7)/l<1/2$. This gives distinct choices with all cross edges.

\topic{Old cells.}
Set
\[
 \beta=10^{-3000},\qquad \theta=10^{-1000},\qquad \alpha=10^{-1000}/\Lambda .
\]
Keep the large cells of size at least $(1-\beta)b$, denoted $S_1,\dots,S_\ell$. Each discarded large cell costs at least $\beta b$ in the deficit of Section 8. Thus
\[
 |V(G)\setminus\bigcup S_i|\le10^{3010}\Lambda b .
\]
A member of $S_i$ misses at most $B+1-|S_i|\le2\beta b$ points outside that cell.

Call a cell rich if it contains at least $\alpha b$ matching edges. Take $\tau=14$ if at least $\alpha r$ cells are rich, and $\tau=0$ otherwise. In the latter case
$\sum_i e(G[S_i])\le3\alpha n$, using $\ell\le2r$. Put
\[
 g=r-\tau-\ell,\qquad a=28-\tau,\qquad \ell-a=k-1-g.
\]
We have $g\le10^{3011}\Lambda$ by $\ell\le2r$ and $|S_i|\le B$.

\topic{Placing $H$.}
Fix $H$ inside $a$ old cells, reserving these indices. When $\tau=0$ use the proper colouring in Section 3 and choose greedily. When $\tau=14$ use the fourteen matching parts of that section. At each step fewer than $500/\alpha$ cells lose more than $\alpha b/4$ points to the already fixed points, by the total missing count. A fresh rich cell remains since $\alpha^2r>10^5$. Enough edges of its matching survive to place all the roles.

If $g<0$, the remaining cells provide at least $k$ colours for $Z$, using the list rule after excluding nonneighbours of $H$. This is impossible, so $g\ge0$.

\topic{Provisional assignments.}
Assign an outside point to $V_i\supset S_i$ if it sees fewer than $\theta b$ points of $S_i$. No point can be assigned twice by \eqref{min}. Each cell receives at most $3\beta b$ new points, by counting their misses to $S_i$. Thus
\[
 (1-\beta)b\le |V_i|\le(1+4\beta)b,\qquad
 \Delta(G[V_i])\le2\theta b,
\]
and each member misses at most $2\theta b$ points outside $V_i$. Denote the unassigned set by $R$. Each of its points sees at least $\theta b$ members of every $S_i$.

\topic{Gaining pairs.}
Begin with the fixed copy of $H$. In unused, unreserved parts $V_i$, choose one of the following configurations at each step, requiring every new point to see all previous choices.
\begin{itemize}
\item A four-cycle in one part gives two pairs of $Z$, using opposite points.
\item Two paths of length two in distinct parts, with all cross edges except possibly between the centres, give three pairs. Pair the centres together and keep each pair of leaves.
\end{itemize}
Mark the one or two parts used and fix the indicated pairs. Each step supplies one more pair than the number of parts used. Continue until no step is possible or $2g+2$ steps have been made. This uses at most $6g+6$ pairs, well below $\lfloor t/2\rfloor$ by Section 4.

Suppose $j$ steps use $u$ parts. Among points in $R$ and in all still available parts together, the number failing to see the fixed choices is at most
\[
 Lb,\qquad L=222\beta+12j\theta .
\]
Here each old point used for $H$ costs at most $2\beta b$ outside its cell. Skip any still available part in which the loss from $S_i$ exceeds $.001b$. The number $f$ skipped is at most $1000L$. For each remaining index take the list $P_i\subset S_i$ seeing all fixed points, of size at least $.998b$.

If $d=g+f-j<0$, the $u+j$ fixed pairs and $\ell-a-u-f$ lists supply at least $k$ colours. The list rule gives the missing pairs and possible singleton, a contradiction. Thus $d\ge0$, which rules out $j=2g+2$. The procedure stops by maximality. In particular $d\le10^{3012}\Lambda$.

\topic{Charging edges of assigned parts.}
Let $I$ be the number of edges internal to the $V_i$ and $X$ the number of missing edges between them. Write $\sigma=\mathbf1_{\{\tau=14\}}$. We claim
\begin{equation}\label{ledger}
 I-X\le\sigma n/2+10^{-950}(1+j)b^2.
\end{equation}
Ignore the $a+u$ reserved or used parts, and in every other part, including skipped ones, remove the points failing to see the choices. This costs at most $2\theta(a+u+L)b^2$ internal edges. Every remaining internal graph is $C_4$-free and every pair of two-edge paths in distinct parts must lack a cross edge other than the centre pair, by maximality.

Here is a short count with ample slack. In each of these graphs on at most $2b$ points, pair incoming edges after orienting edges out of successive minimum-degree vertices. By the common-neighbour count \eqref{zara} proved in Section 17, the outdegree is at most $3\sqrt b$. The edges left after pairing have maximum degree at most $3\sqrt b+1$. Continue removing two-edge paths until a matching remains. Thus each vertex occurs as a leaf at most $7\sqrt b$ times and in at most $2b$ paths altogether. A missing edge blocks at most $28 b^{3/2}$ pairs of paths since at least one endpoint must be a leaf. If $Q$ is the number of paths and $q_*$ the largest count in one part, then
\[
 28 b^{3/2}X\ge Q(Q-q_*)/2,\qquad q_*\le 3b^{3/2}.
\]
Consequently $2Q-X\le 230 b^{3/2}$, by separating $Q\ge112 b^{3/2}$ from the opposite case. The remaining matching has at most $n/2$ edges, and for $\tau=0$ at most $3\alpha n+10^{3010}\Lambda b$, since each edge outside the original cell matchings needs a new point. Indeed $\alpha n/b^2\le\theta$, $10^{3010}\Lambda/b\le10^{-3}/10^{2\cdot10^{10}}$ and $230/\sqrt b<10^{-960}$. This proves \eqref{ledger}.

\topic{The residual budget.}
Give points of $R$ weight $x_v=1/b$. Let $Z_0$ count missing edges from $R$ to all assigned parts divided by $b^2$. With $P(x)=2|R|/b-D(x)$, where $D(x)$ counts ordered missing pairs in $R$ including the diagonal divided by $b^2$, we have
\begin{equation}\label{budget}
 P(x)-2Z_0\ge g-10^{-940}(1+j).
\end{equation}
Indeed the ordered missing count on the full graph is at most
$(r+\tau+196/p)b^2-\sigma n+2r$ by comparison with $T_r(n)$ or the balanced matching construction on $p$ parts. Use $\sum |V_i|^2\ge 2b(n-|R|)-\ell b^2$, subtract $2(I-X)$, and add the terms from $R$. For the matching construction the ordered count is at most $n^2/p-n+5p/4$ by balancing. The terms $196/p+2r/b^2$ are below $10^{-950}$ by Section 4.

\section{A direct pair bound}\label{peel}
Write $K_j(2)$ for $j$ pairs of distinct vertices with all edges between different pairs. A graph without $K_{d+1}(2)$ is called admissible at index $d$ in Sections 10--12. We will use a result for arbitrary such graphs, independently of $F$. The constants in Sections 10--12 are local to that argument.

\topic{Notation.}
For nonnegative weights $x$ of total mass $m$, let $D_{uv}$ equal one for a missing adjacency, including $u=v$, and zero otherwise. Write
\[
 |A|_x=\sum_{v\in A}x_v,\quad d_A(v)=\sum_{z\in A}D_{vz}x_z,\quad
 D(x)=\sum_{v,z}D_{vz}x_vx_z,\quad P(x)=2m-D(x).
\]
Use $d_x$ for the full missing mass, $D(A)$ for the form restricted to $A$, and $D(A,B)$ for the sum with first variable in $A$ and second in $B$. Put
\[
 Q(x)=\sum_v x_v^2,\qquad F_{C,l}(x)=P(x)-C\sum_v(x_v-l)_+^2.
\]
Restrictions of a vector are extended by zeros. We work on positive support unless stated otherwise.

\topic{Pair bound.}
Fix an integer $d_0\ge0$. Put
\[
 M_0=10^{10^{10}},\qquad C=M_0(d_0+1),\qquad b\ge M_0^2(d_0+1),\qquad
 l=1/b,\quad L=l+1/C.
\]
The parameters stay fixed as the index decreases. For $d=0,\ldots,d_0$ write
\[
 h_j=L+\sqrt L/j\quad (j\ge1),\qquad
 E_d=10^{-960}+10^{12}\sum_{j=1}^d h_j\le10^{-950}.
\]
Indeed $1/j\le 2(\sqrt{j}-\sqrt{j-1})$, so the sum is at most $dL+2\sqrt{dL}$, and $dL\le2/M_0$.
For every admissible graph at index $d$ and all nonnegative $x$ we prove
\begin{equation}\label{pairbound}
 F_{C,l}(x)\le d+E_d .
\end{equation}
The penalty only charges weight above $l$. For example, at constant weight $1/b$ on $N$ points this gives $2N/b-(N^2-2e(G))/b^2\le d+E_d$.
For $0\le d\le99$ we prove a stronger bound with $\omega=10^{-1000}$.
\begin{equation}\label{small}
 \max_v x_v\le c_d:=10^{-10^8(d+1)}
 \quad\Longrightarrow\quad P(x)\le d+2^d\omega .
\end{equation}
For $d\le\min(99,d_0)$ this implies \eqref{pairbound}. The quadratic penalty guarantees a maximum of $F_{C,l}$ on the nonnegative orthant. There $d_x(v)+C(x_v-l)_+=1$ on positive coordinates, so $x_v\le L\le c_d$.

\topic{A coarse estimate.}
In the complement on the support, a maximum dissociation set has size $q\le2d+1$. Indeed $2d+2$ of its points can be paired to cover every missing edge. As in Section 5 at most $q$ outside vertices miss just one anchor and none see all anchors. Thus if $d_x\le1$ and $\max x_v\le H$,
\[
 2m-3qH\le q .
\]

\topic{Selecting two points.}
We prove \eqref{small} by induction. At $d=0$ there is at most one vertex and $P\le2c_0$. Suppose $1\le d\le99$, $m\le101$, $d_x\le1$, $\max x_v\le10^{-5000}c_{d-1}$. Define the slack
\[
 S=\sum_v x_v(1-d_x(v)).
\]
Take a point $u$ with $a=d_x(u)\ge.99$, write $A$ for its nonneighbours including itself and $W=V\setminus A$. Put $\Delta=D(A,W)$. Deleting $A$ costs
\[
 P(x)-P(x|_W)=2\sum_{v\in A} x_v(1-d_x(v))+D(A)\le2S+a-\Delta.
\]
A second point $v\ne u$ leaves the common neighbourhood of $u,v$, admissible at index $d-1$.

If $\Delta\le\omega/100$, choose $v\in A\setminus\{u\}$ with $d_W(v)\le2\Delta$ by averaging. This costs at most another $4\Delta$ in $P$. Otherwise for $z\in W$ define
\[
 w_z=d_A(z)/a,\qquad p_z=1-w_z.
\]
If any $p_z<\Delta/4$, use that $z$ as second point. Its additional cost is at most $2(1-a+\Delta/4)$ since $d_W(z)\le1-aw_z$. In both cases apply induction on the remaining set with unchanged weights.

\topic{Inverse weighting.}
In the remaining case sample $v$ in $A$ with probabilities $x_v/a$. Retain $z\in W$ with weight $y_z=x_z/p_z$ if it sees $v$, and zero otherwise. We have $p_z\ge\Delta/4>\omega/400$. For $z,t\in W$, let $p_{zt}$ be the probability both see $v$. Then
\[
 \mathbb E|W|_y=|W|_x,\qquad
 \mathbb E D(y)\le\sum_{z\in W}x_z\,d_W(z)/p_z .
\]
Indeed $p_{zt}\le(p_z+p_t)/2$. The resulting extra cost over $D(W)$ is at most
\[
 \sum_{z\in W}x_z w_z\frac{1-aw_z}{p_z}
 \le\Delta+\frac{4(1-a)}a
 \le\Delta+6(1-a),
\]
using $(1-aw_z)/p_z=a+(1-a)/p_z$, $\sum_W x_z w_z=\Delta/a$ and $p_z\ge\Delta/4$. The induction hypothesis applies for $v\ne u$, since the weights stay below $c_{d-1}$. On $v=u$ use $P(y)\le2m\cdot400/\omega$. Its contribution is below $\omega/100$ by the cap on $x_u$.

Combining the three cases gives
\begin{equation}\label{step}
 P(x)\le d+2^{d-1}\omega+2S+6(1-a)+\omega/10 .
\end{equation}
In the inverse weighting case one may also add the following nonnegative term to the left side, the exact saving in the two-point estimate:
\begin{equation}\label{saving}
 \sum_{z,t\in W}D_{zt}x_zx_t\frac{p_z+p_t-2p_{zt}}{2p_zp_t}.
\end{equation}

\topic{Finding small slack.}
Suppose \eqref{small} fails. Maximize $P$ in the box with cap $c_d$. At positive coordinates the derivative condition gives $d_x(v)\le1$. Thus $m\le101$ by the coarse estimate. Write $f=P(x)-d>2^d\omega$. We will enlarge the cap until $S\le f/1000$.

Put $h=10^{-1010}$. If $S>f/1000$, increasing the cap by the factor $1+h$ and remaximizing gives at least the value at $(1+h)x$, an increase of
\[
 2hS-h^2D(x)\ge hf/1000
\]
since $D(x)\le101$. The same coarse estimate applies at every maximum. In at most $10^7/h$ steps the desired bound on $S$ must hold. Otherwise $f$ increases by a factor of at least $\exp(5000)$, impossible as $P\le202$. The cap grows by at most $\exp(10^7)$, keeping it below $10^{-5000}c_{d-1}$.

Now $P=m+S$ implies $m>d$. Pick a point with $1-a\le S/m$. Since $S\le f/1000$ and $f=m+S-d$, we have $S/m\le1/999$ and $a\ge.99$. Formula \eqref{step} gives $f\le 2^{d-1}\omega+.008f+\omega/10$, a contradiction. This proves \eqref{small}.

\topic{Role of the two choices.}
The first point restricts the problem to $W$. The second is sampled inside the missing neighbourhood of the first. The loss $\Delta$ in the second step is already credited in the first. We will use the saving \eqref{saving} to recover actual parts from near equality.

\section{Removing a large part}\label{second}
We prove \eqref{pairbound} for $d\ge100$ by induction with $C,l,d_0$ fixed. For stability we allow an additional linear penalty. Put
\[
 \Phi(x)=F_{C,l}(x)-\gamma\sum_v(x_v-l)_+,\qquad 0\le\gamma\le10^{-4}.
\]
At a maximum on the nonnegative orthant, each positive coordinate satisfies
\[
 1-\gamma/2\le d_x(v)+C(x_v-l)_+\le1,\qquad x_v\le L.
\]
For the upper bound take $\gamma=0$. In both applications we may assume $\Phi(x)\ge d-.001$. Since
\[
 \Phi(x)\le (1+\gamma/2)m+Cl\sum_v(x_v-l)_+\le(1+\gamma/2+Cl)m,
\]
we have $m\ge .9999d$.

\topic{Many large cells.}
Use the maximum dissociation set of Section 10, denoted here by $U$, of order $q$.
For each pair $e=uv$ of anchors let $C_e$ be the outside points missing
exactly $u,v$, $m_e=|C_e|_x$, $w_u=\sum_{e\ni u}m_e$ and $M=\sum_e m_e$.
Counting at least three misses outside these cells except at the single misses gives
\[
 M\ge3m-5qL-q\ge .999d-1.01 .
\]
Each $C_e$ induces a matching since a path of length two could replace its two anchors.
Let $P_e$ be the union of the other cells sharing an anchor with $e$.
Two points of $C_e$ have at most $q$ common neighbours in $P_e$,
since two neighbours with the same third anchor would permit a four-for-three exchange.
For $z\in P_e$ put $a_z=|C_e\cap N(z)|_x$. Expanding the square gives
\[
 \sum_{z\in P_e}x_z a_z^2
 \le L\sum_{z\in P_e}x_z a_z+qL m_e^2 .
\]
The first term accounts for the diagonal. Thus by Cauchy--Schwarz and
$|P_e|_x\le2$,
\[
 \sum_{z\in P_e}x_z a_z\le3L+2\sqrt{qL}\,m_e .
\]

Every point of $C_e$ misses at least $m_e-L$ there.
Using $|P_e|_x=w_u+w_v-2m_e$, we get
\[
 m_e(w_u+w_v-m_e)\le (1+L+2\sqrt{qL})m_e+3L .
\]
Summing and applying $\sum_u w_u^2\ge4M^2/q$ gives
\[
 \frac{\sum_e m_e^2}{M}\ge4M/q-1-L-2\sqrt{qL}-3q^2L/M>.967 .
\]
Here $d\ge100$, $q\le2d+1$ and $qL\le10^{-100}$. Since $m_e\le 1+L$, the cells of mass greater than $.96$ have total mass at least $.007M/(.04+L)$. There are $t\ge .1d$ such cells, denoted $B_i^0$, with masses $s_i^0$.

\topic{A deletion test.}
If $a$ pairs with all edges across pairs are prescribed, for $1\le a\le3$, let $A$ be the points missing at least one of the $2a$ vertices, including those vertices themselves. The complement of $A$ is admissible at index $d-a$. Writing $z_v=(x_v-l)_+$, the cost of deleting $A$ in $\Phi$ is at most
\begin{align*}
 &2\sum_{v\in A}x_v(1-d_x(v)-Cz_v)+D(A)+C\sum_{v\in A}(2x_v z_v-z_v^2)\\
 &\hspace{50pt}\le(1+\gamma+Cl)|A|_x.
\end{align*}
Indeed $D(A)+C\sum_A x_v z_v\le |A|_x$ and $(x_v-z_v)z_v\le lx_v$. Induction bounds the remaining objective by $d-a+10^{-950}$. Hence $|A|_x\le a-.1$ is impossible.

\topic{Disjoint enlargements.}
Enlarge $B_i^0$ by all support points outside it with missing mass at most $.14$ outside $B_i^0$, except those with $d_x(v)\le .28$. There is at most one such exceptional point by the deletion test for one pair. Write $B_i=B_i^0\cup Y_i$, $s_i=|B_i|_x$. A point of $B_i^0$ misses at most $1-s_i^0+L<.05$ outside it. A member of another initial cell misses more than $.95$ in its own initial cell, outside the first one. Two enlarged sets cannot meet, since simultaneous eligibility outside the initial cells would imply $d_x(v)\le .28$.

Any $2a$ chosen points are counted among the nonneighbours removed by the deletion test. Charge each original $B_i^0$ once, of mass at most $1+L$, then at most $.14$ per chosen point outside its original cell, including the diagonal where necessary. A four-cycle in $B_i$ supplies two pairs at deletion mass at most $1+L+4(.14)$. Two paths of length two in different $B_i,B_j$ with all cross edges except possibly between the centres supply three pairs at deletion mass at most $2+2L+6(.14)$. The deletion test rules out both configurations.

\topic{Weighted path packing.}
Write $J_i$ for the ordered weight of internal edges of $B_i$. In any induced subgraph of $B_i$ on mass $s$ and squared mass sum $Q$ the ordered edge weight satisfies
\[
 J\le 2s\sqrt Q,\qquad Q\le Ls .
\]
Indeed omit a heaviest neighbour at each nonisolated vertex, leaving neighbour mass $e_v$. Then $e_v^2$ is at most the weighted sum over ordered pairs of distinct neighbours, since the sum of squared neighbour weights is at most their maximum times their sum. Each distinct pair has at most one common neighbour, so $\sum_v e_v^2\le s^2$. Cauchy--Schwarz bounds $\sum_v x_v e_v$ by $s\sqrt Q$. The omitted neighbours contribute at most the same amount. Since $s_i^2-J_i\le s_i$, we have $s_i\le1.001$.

Orient edges out of a vertex of least weighted degree as it is removed. By the preceding bound the weighted average degree at the current deletion is at most $2\sqrt{Ls_i}$, so each vertex has outgoing neighbour mass at most $3\sqrt L$. Give each edge $uv$ capacity $x_u x_v$. At each centre repeatedly pair two distinct incoming edges of positive remaining capacity, placing on the resulting path the smaller of those capacities and subtracting that weight from both. Each step exhausts an edge. At most one incoming edge per centre retains capacity. With $\pi_i$ the sum of path weights in $B_i$, this gives
\[
 J_i\le4\pi_i+2Ls_i .
\]
The total weight of paths using $v$ as a leaf is at most $3\sqrt L\,x_v$, and of those using it at all at most $s_i x_v$, by the incident capacities.

For $i\ne j$ put $X_{ij}=D(B_i,B_j)$ and $W_i=D(B_i,V\setminus B_i)/s_i$. Every pair of paths across these cells must lack a cross edge with at least one leaf endpoint. Charging the product of their weights to such an edge and allowing either orientation gives
\[
 \pi_i\pi_j\le 8\sqrt L\,X_{ij},\qquad
 2\sum_{i<j}X_{ij}\le\sum_i s_i W_i .
\]

\topic{Selecting a cell.}
Some cell satisfies
\[
 J_i\le .001 W_i+10^9 h_d.
\]
Otherwise $J_i\le4\pi_i+2Ls_i$ gives $\pi_i>10^8 h_d$ and $W_i<5000\pi_i$ for every $i$. Hence
\[
 \frac{t-1}{2}\min_i\pi_i\sum_i\pi_i
 \le\sum_{i<j}\pi_i\pi_j
 \le 3\cdot10^4\sqrt L\sum_i\pi_i ,
\]
impossible since $t-1\ge .09d$ and $h_d\ge\sqrt L/d$. This step distributes the four-cycle-free edge cost over many cells.

Suppress $i$ for the selected cell. Write $O=V\setminus B$, $\delta=1-s$, $w_v=d_B(v)/s$ for $v\in O$ and $W=\sum_{v\in O}x_v w_v$. For $u\in B$ its external missing mass $b_u=d_O(u)$ satisfies
\[
 b_u\le1-s+|N(u)\cap B|_x,\qquad
 \sum_{u\in B}x_u b_u=sW .
\]

\topic{Two choices.}
Choose two independent points of $B$ proportionally to weight. For $v\in O$ put $p_v=1-w_v$ and retain $v$ with weight $y_v=x_v/p_v$ if it sees both choices. Use zero otherwise, also when $p_v=0$. Set $y=0$ on $B$. Then
\[
 \mathbb E\sum_v y_v=|O|_x-W .
\]
For $p_v>0$ the expected increase of $(x_v-l)_+$ is at most $p_v^2(x_v/p_v-x_v)\le x_vw_v$. For the squared penalty,
\[
 \mathbb E(y_v-l)_+^2=(x_v-p_vl)_+^2
 \le (x_v-l)_+^2+2l x_vw_v ,
\]
by the difference of squares. For $p_v=0$ use only the inequalities, since the new weight is zero.

\topic{Saving in the quadratic form.}
For $v,z\in O$ let $p_{vz}$ be the probability that a single choice sees both. Put $R_{vz}=p_{vz}^2/(p_vp_z)$ if the denominator is positive and zero otherwise. Since $p_{vz}\le\min(p_v,p_z)$,
\[
 1-R_{vz}\ge\Pr(\text{one choice misses }v\text{ and sees }z).
\]
Indeed for positive denominators $R_{vz}\le p_{vz}/p_z$. Thus
\begin{align*}
 G&=D(x\mathbf1_O)-\mathbb E D(y)
   =\sum_{v,z\in O}D_{vz}x_vx_z(1-R_{vz})\\
 &\ge\sum_{v\in O}x_v w_v d_O(v)-\frac1s\sum_{u\in B}x_u b_u^2\\
 &\ge (.14-|Y|_x-1+s)W-J/s-L
 \ \ge\ .10W-J/s-L .
\end{align*}
The second line subtracts the cost of missing both vertices, bounded by the average squared external missing mass. For the third use $d_O(v)\ge .14-|Y|_x$ except for at most one point of weight at most $L$, and
$b_u^2\le(1-s)b_u+b_u|N(u)\cap B|_x$ with $b_u\le1$.
Here $s-|Y|_x=s^0>.96$.

Expanding across $B,O$, ignoring the penalties saved on $B$, yields
\begin{align*}
 \mathbb E\Phi(y)&\ge \Phi(x)-1+\delta^2-J-(2\delta+\gamma+2Cl)W+G\\
 &\ge \Phi(x)-1+\delta^2+.01W-10^{10} h_d.
\end{align*}
Here $2sW$ in the cross term offsets most of the linear loss $2W$. We used $\delta<.04$ and the choice of $J$. A collision has probability at most $L/s<2L$, and $\Phi(y)\le\Phi(x)$ by maximality even on a collision. Conditioning on distinct points therefore gives some such outcome with
\begin{equation}\label{pairgain}
 \Phi(y)\ge\Phi(x)-1+\delta^2+.01W-10^{11} h_d.
\end{equation}
Indeed the negative terms $1+10^{10}h_d$ are inflated by at most $(1-2L)^{-1}$. The support of this $y$ is admissible at index $d-1$. For $\gamma=0$ apply induction there to prove \eqref{pairbound} at $d$, since the error allowance increases by $10^{12}h_d$. No stability assertion was used.

\section{Stability from direct pair selection}\label{clone}
Use the parameters $d_0,b,C,l,L$ from Section 10 and $\gamma=10^{-4}$ in $\Phi$. Suppose the graph is admissible at index $d_0$ and each vertex misses at most $(1+10^{-1000})b$ actual vertices, counting itself. We prove that
\begin{equation}\label{stab}
 \max \Phi(x)\ge d_0-10^{-800}
 \quad\Longrightarrow\quad
 \text{there are $d_0$ disjoint cores as in \eqref{cores}.}
\end{equation}
The external degree bound holds even in a larger host if the assumed total missing count holds there. All maxima are over nonnegative weights on the current induced graph.

\topic{Large indices.}
At index $d\ge100$ take a maximizer with $\Phi(x)\ge d-e$, where initially $e=10^{-800}$. Section 11 gives a pair of distinct points, with
\[
 \Phi(y)\ge d-1-e+(1-s)^2+.01W-10^{11}h_d .
\]
By \eqref{pairbound} at $d-1$, $(1-s)^2\le e+E_{d-1}+10^{11}h_d$. Keep $B$ for one core and pass to the positive support of $y$, disjoint from $B$. Reoptimize at the next index. The total error satisfies
\[
 e\le10^{-800}+10^{11}\sum_{j=1}^{d_0}h_j<2\cdot10^{-800}.
\]
At each maximum in this process, including the last small index, the mass above the cap satisfies
\begin{equation}\label{infl}
 \sum_v(x_v-1/b)_+\le10^{-794}
\end{equation}
by \eqref{pairbound} and the linear penalty in $\Phi$. Each saved $B$ has $|s-1|\le10^{-398}$ and ordered internal edge weight $J\le2s\sqrt{sL}$. Removing its vertices of internal weighted degree exceeding $10^{-20}$ leaves mass at least $1-10^{-40}$. We convert each set using the weights at its own step.

\topic{Small indices.}
For $d=0$ there is nothing to add. For $1\le d\le99$ take a maximizer as above. Here $P(x)\ge d-2\cdot10^{-800}$, $d_x\le1$, and $\max x_v\le L\le c_d/10$. For $S=m-D(x)$, applying \eqref{small} to $(1+10^{-400})x$ gives
\[
 0\le S\le10^{-390},\qquad |m-d|\le10^{-380}.
\]
Indeed scaling by $1+t$ changes $P$ by $2tS-t^2D(x)$ and $D(x)\le m\le101$.

\topic{Near equality of missing neighbourhoods.}
Call a point regular if $d_x(v)\ge1-10^{-300}$. The other points have mass at most $10^{-90}$. Write $A_u$ for the missing neighbourhood of $u$, including $u$, and $\Delta_u=D(A_u,V\setminus A_u)$. We claim that, up to mass $10^{-54}$, the regular points satisfy $\Delta_u\le10^{-46}$.

For a regular $u$, put $A=A_u$, $W=V\setminus A$, $a=|A|_x$. If $\Delta_u>10^{-250}$ the alternative $p_z<\Delta_u/4$ of Section 10 is impossible since it would give
\[
 P(x)\le d+2^{d-1}\omega+2S+(1-a)-\Delta_u/2.
\]
Thus inverse weighting applies, and \eqref{step} with the saving \eqref{saving} bounds that saving by $10^{-290}$. In particular
\begin{equation}\label{p4}
 \sum_{z\in W}x_z \sum_{i\in A\cap A_z,\ j\in W\cap A_z}
 x_i x_j(1-D_{ij})\le10^{-249}.
\end{equation}
Indeed for $z,j\in W$ the mass of $i\in A$ missing $z$ and seeing $j$ is $a(p_j-p_{zj})$. Use symmetry in \eqref{saving} and $p_zp_j\le1$. If $\Delta_u\le10^{-250}$ the same bound follows directly by summing over $j$ first, since $d_x(z)\le1$.

We will also need a quadratic inequality. For disjoint sets $I,J$ of masses $i,j\ge10^{-50}$,
\begin{equation}\label{psd}
 D(I)/i^2+D(J)/j^2-2D(I,J)/(ij)\ge-10^{-670}.
\end{equation}
Here is the reason for this inequality. Apply \eqref{small} to $x\pm10^{-60}(x|_I/i-x|_J/j)$ and add. The two vectors are nonnegative and well below the cap. Their linear terms cancel, and the possible loss after division by $10^{-120}$ is at most $3\cdot10^{-680}$. The use of both signs is important since the missing-adjacency matrix need not be positive semidefinite.

\topic{Reading the four-point count.}
In \eqref{p4} the points $u,i,z,j$ form a path in the complement. All other adjacencies on the path are present in the original graph. The next step uses the count with $u$ fixed and then sums in the opposite order. In particular, we will not need an error bound for every pair $u,z$ separately.

Fix a regular $z$ with $\Delta_z>10^{-46}$. For $u$ outside $A_z$ integrate $|A_z\cap A_u|_x$ with weight $x_u$. The result is $\Delta_z$. Since $m\le101$, regular $u$ with $|A_z\cap A_u|_x\ge10^{-50}$ have mass at least $10^{-47}$. For every such $u$ put
\[
 I=A_z\cap A_u,\qquad J=A_z\setminus A_u,\qquad i=|I|_x,\quad j=|J|_x .
\]
We have $j\ge10^{-48}$. Otherwise select $z$ first and $u$ second. Removing $A_z$ costs at most $1+2S-\Delta_z$, and the additional cost at most $2|A_u\setminus A_z|_x\le2(j+10^{-300})$, contradicting \eqref{small} at $d-1$.

Put $t=1-D(I,J)/(ij)$. By \eqref{psd} the two internal edge densities $1-D(I)/i^2$ and $1-D(J)/j^2$ sum to at most $2t+10^{-670}$. Thus
\[
 10^{-46}<\Delta_z\le |A_z|_x-D(A_z)
 \le 10^{-300}+4t+10^{-670}.
\]
It follows that $t>10^{-47}$. The inner sum of \eqref{p4} for this ordered pair $u,z$ is $ijt\ge10^{-145}$. Summing \eqref{p4} over regular $u$ with weights $x_u$ therefore bounds the mass of these exceptional $z$ by $101\cdot10^{-249+145+47}<10^{-54}$.

\topic{Extracting the last sets.}
For every regular $z$ with $\Delta_z\le10^{-46}$ take
\[
 B_z=\{v\in A_z:d_{V\setminus A_z}(v)\le10^{-23},\ v\text{ regular}\}.
\]
Its mass is at least $1-2\cdot10^{-23}$, and each of its points has internal neighbour mass at most $2\cdot10^{-23}$. Also $|A_v\triangle A_z|_x\le3\cdot10^{-23}$ for $v\in B_z$. Choose a maximal disjoint family of these sets. For every eligible $y$ its set meets some selected $B_z$, hence $|A_y\triangle A_z|_x\le6\cdot10^{-23}$. Such $y$ outside $A_z$ have total mass at most $2\Delta_z$ for this $z$, since each misses at least half a unit there. Each selected $z$ thus accounts for at most $1+2\cdot10^{-46}$ eligible mass. Since $m$ is within $10^{-380}$ of $d\le99$, at least $d$ sets are selected.

\topic{Returning to ordinary vertices.}
Each of the $d_0$ sets thus obtained has mass at least $1-10^{-21}$, and every member has internal neighbour mass at most $10^{-20}$. The weights for each set satisfy \eqref{infl}. Each member therefore misses at least $1-2\cdot10^{-20}$ mass there. Among its at most $(1+10^{-1000})b$ nonneighbours, fewer than $10^{-18}b$ can have weight below $1/(2b)$, by the bound on total excess above $1/b$. Its internal neighbours of such low weight have total mass at most $10^{-20}$.

Discard all points of weight below $1/(2b)$ in the set. By the preceding calculation at any one member this costs less than $10^{-18}$ in mass. Hence the remaining set contains at least $(1-2\cdot10^{-18})b$ actual vertices by \eqref{infl}. It has maximum internal degree at most $2\cdot10^{-20}b$. Using the total missing count for any remaining member gives the upper size bound and the external bound. We have obtained disjoint sets $G_i$ with $\epsilon=10^{-16}$ satisfying
\begin{equation}\label{cores}
 \big||G_i|-b\big|\le\epsilon b,\quad
 \Delta(G[G_i])\le\epsilon b,\quad
 \max_{v\in G_i}|(V(G)\setminus G_i)\setminus N(v)|\le\epsilon b .
\end{equation}
This proves \eqref{stab}. The sets need not exhaust the host.

\topic{Why the small-index argument is separate.}
The estimate on the largest cell in Section 11 needs many anchors. For small indices one can instead test the saving from a single choice of the first point. The four-point count in \eqref{p4} detects vertices with different missing neighbourhoods, and \eqref{psd} controls the parts of a missing neighbourhood on opposite sides of a cut. Both arguments use pairs of actual vertices.

\section{Choosing the old pairs}\label{recovery}
Return to Section 9, restoring its notation for $L$. In every remaining list $P_i$ draw two distinct points uniformly as an ordered pair, independently across lists. Condition on all cross edges being present among the chosen pairs. Denote this event by $\mathcal A$. The common neighbours in $R$ of all these pairs and the fixed choices induce a graph admissible at index $d=g+f-j$. Indeed another $d+1$ pairs would bring the number of colours used for $Z$ to
\[
 u+j+\ell-a-u-f+d+1=k .
\]
In the odd-$t$ case use only one point of the last pair. The copy of $H$ is already fixed.

\topic{Trimming the remainder.}
Keep in $R$ only the points seeing all fixed choices. Among these survivors discard every point for which $|P_i\cap N(v)|<\theta b/2$ for some $i$. Such a cell has lost at least $\theta b/2$ points, so there are at most $2L/\theta$ such cells. For each, at most $3\beta b$ points of $R$ see so few members, by the $2\beta b$ external bound. The total loss is at most $(L+6\beta L/\theta)b$.

Write $R_1$ for what remains, $x_v=1/b$ there and zero elsewhere. For the remaining lists put
\[
 w_i(v)=|P_i\setminus N(v)|/|P_i|,\quad
 L_v=\sum_i w_i(v),\quad p_v=\prod_i(1-w_i(v)).
\]
Here $L_v\le1.01$ and $p_v\ge\theta/10$. For the latter bound, if every $w_i\le.6$, use $\log(1-w_i)\ge-w_i/.4$. Otherwise all other losses sum to at most $.41$ and the worst list has seen fraction at least $\theta/3$.

Let $T=\sum_{R_1}x_v L_v$. Since the original $S_i$ have mass at least $1-\beta$, the deficit caused by normalizing list sizes satisfies
\[
 (1-\beta)T\le Z_0+3\beta L .
\]
Indeed $\sum_{R_1}x_v w_i(v)\le2\beta$ by counting incidences from $P_i$, and $\sum_i|S_i\setminus P_i|/b\le L$. Deleting weight $a'$ costs at most $2a'$ in $P$. Therefore
\begin{equation}\label{trim}
 P(x)-2T\ge g-10^{-930}(1+j)-2\beta T .
\end{equation}

\topic{Conditional sampling estimate.}
For one point $v\in R_1$ let $E_v$ mean that all chosen pairs see it. For two points $v,z$ let
\[
 p_{vz}=\prod_i (1-w_i(v)-w_i(z)+w_i(v,z)),
\]
where $w_i(v,z)$ is the fraction missing both. Put $\kappa=10^{10}\beta$. We use
\begin{align}
 |\Pr(E_v\mid\mathcal A)/p_v^2-1|&\le\kappa L_v, \label{cond1}\\
 \Pr(E_v\cap E_z\mid\mathcal A)&\le p_{vz}^2(1+\kappa(L_v+L_z)).\label{cond2}
\end{align}
These are relative estimates. A constant loss per list would not suffice.

To prove them, allow previously restricted lists of length at least $.3b$. Use one variable per list. Forbid a missing cross edge between the two pairs at each pair of indices, writing $p_{ij}'$ for its probability. For any fixed value at one index, the sum of these probabilities over other indices is at most $30\beta$, by the two external bounds and uniform marginals. The same holds without fixing the value. Hence the selection rule in Section 9 applies with charges $2p_{ij}'$, so $\mathcal A$ has positive probability. Conditional on $\mathcal A$, the probability of any particular value at one index is between $1-100\beta$ and $1+100\beta$ times its product-law probability. For the upper bound use inflation, at most $(1-60\beta)^{-1}$ by the product inequality. For the lower bound first avoid all events not incident with this index. They leave its law unchanged. After fixing the value, each incident failure probability increases over its fixed-value estimate by a factor at most two by the same inflation rule on the other variables. A union bound then proves the lower estimate. For events on at most four indices the upper inflation is at most $1+1000\beta$.

Expose the restrictions to see the specified point or points first at indices where the forbidden fraction $w$ is at most $.6$. The product law after the earlier restrictions is uniform on ordered distinct pairs in each reduced list. Conditioning it on $\mathcal A$ gives the successive conditional law. Previously restricted lists still exceed $.3b$. With $N=|P_i|$ the unconditioned success probability for the current pair is
\[
 (1-w)^2-\frac{w(1-w)}{N-1}.
\]
Apply the one-index estimate to failure, of probability at most $2w$. Thus the conditional success factor divided by $(1-w)^2$ differs from one by at most $10^4\beta w$.

For a single point at most one index remains. Use the one-index estimate on success there, with relative correction for distinctness at most $10/(\theta b)<\beta$. For two points at most four indices remain. Use joint upper inflation there and bound the probability of drawing two distinct good points by the square of their fraction. The presence of any such index implies total loss at least $.6$. Multiplying proves \eqref{cond1}--\eqref{cond2}, since the sum of forbidden fractions is at most $2.02$. If the common list is empty the upper bound holds directly.

\topic{A quadratic saving.}
Put $R_{vz}=p_{vz}^2/(p_vp_z)$ and $L_{vz}=\sum_i w_i(v,z)$. Then
\[
 1-R_{vz}\ge1-p_{vz}/p_z\ge1-\exp(-(L_v-L_{vz}))
 \ge (L_v-L_{vz})/2.
\]
The product for the ratio has individual losses $(w_i(v)-w_i(v,z))/(1-w_i(z))$. Also
\[
 \sum_{v,z}x_vx_z L_{vz}\le 2\beta T,
\]
by squaring the mass missed by each individual list member and then averaging over its list.

Use the objective of Section 12 with $d_0=d$, $\gamma=10^{-4}$ and $l=1/b$. With $M_0=10^{10^{10}}$, the size requirement $b\ge M_0^2(d+1)$ follows from $d\le10^{3012}\Lambda$ and Section 4. Under the conditional law put
\[
 t_v=1+(1-p_v)/50,\qquad y_v=\mathbf1_{E_v}\,x_v t_v/p_v.
\]
By \eqref{cond2} the ordered quadratic term satisfies
\[
 \mathbb E D(y)\le D(x)+2\beta T .
\]
Indeed $t_vt_z(1+\kappa(L_v+L_z))\le 1+.03(L_v+L_z)$. The additional terms cost at most $.06\sum x_v L_v d_x(v)$ by symmetry and $R_{vz}\le1$. The saving from $1-R_{vz}$ is at least half this sum without the factor $.06$, less $\beta T$. This proves the displayed bound. For the truncated penalty, $x_v=l$ and \eqref{cond1} give
\[
 C\mathbb E\sum_v(y_v-l)_+^2
 \le Cl\sum_v(1+\kappa L_v)x_v(t_v-p_v)^2
 \le 20Cl\,U/\theta,\qquad U=\sum_v x_v p_v(1-p_v),
\]
where in the last comparison we use $t_v-p_v=1.02(1-p_v)$ and $p_v\ge\theta/10$.

\topic{Paying for the change of weights.}
From \eqref{cond1} and $p_v\ge1-L_v$,
\[
 2\mathbb E\sum y_v\ge2\sum x_v-2T+.04 U-3\kappa T .
\]
Moreover
\[
 \mathbb E\sum_v(y_v-1/b)_+
 \le \sum_v(1+\kappa L_v)x_v p_v(t_v-p_v)\le2U .
\]
Since $1-p_v\ge 1-e^{-L_v}\ge L_v/2$, we have $U\ge\theta T/20$. Since $Cl\le1/M_0$, we have $(.04-2\gamma-20Cl/\theta)\theta/20>3\kappa+4\beta$. Thus the linear gain absorbs both penalties and all errors proportional to $T$. Using \eqref{trim} gives
\[
 \mathbb E \Phi(y)\ge g-10^{-920}(1+j).
\]
The factor $t_v$ slightly increases the weights of points that often fail to see a pair. It pays for normalization even when the total loss $T$ grows with the parameters.

Every outcome is admissible at index $d$. The upper bound \eqref{pairbound} therefore gives
\[
 g-10^{-920}(1+j)\le d+10^{-950}=g+f-j+10^{-950}.
\]
But $f\le1000(222\beta+12j\theta)$, so $j=0$ and $f=0$. Hence $d=g$ and some outcome gives $\Phi(y)\ge g-10^{-920}$. Apply Section 12 to that outcome. This supplies $g$ cores disjoint from the $\ell$ original cells, which themselves satisfy \eqref{cores}. Thus we have $r-\tau$ cores. For $\tau=14$ at least $\alpha r$ old cores have at least $\alpha b$ matching edges.

\topic{Dependencies.}
The edge count in Section 9 used only the elementary common-neighbour inequality in Section 17. The direct pair bound of Sections 10--11 concerns arbitrary graphs without $K_{d+1}(2)$. Section 12 applied it before any structural assertion about $F$ was used in this section. The argument does not require an estimate on the probability of a simultaneous blowup.

\topic{The exponent.}
The residual index is at most a constant times $\Lambda$. Truncation avoids a charge of order $C|R|/b^2$ on the original weights. The path estimate in Section 11 reduces the accumulated cost to order $d_0L+\sqrt{d_0L}$. The size condition is linear in $\Lambda$, as it is in Sections 7--8. The pruning step requires $\Lambda$ at least a large multiple of $r/b$. These conditions meet when $b$ is a sufficiently large multiple of $\sqrt r$. This is a sufficient scale for this proof. It gives no lower bound on the optimal range of Theorem B.

\section{The case of \texorpdfstring{$r$}{r} cores}\label{poor}
For $\tau=0$ we use \eqref{cores}, $F$-freeness, $e(G)\ge E(n)$, $b\ge10^{40}$ and at most $1.041b$ misses per point. A point is high if it sees at least $.01b$ points in every core. Keep the $h$ high points separate. Assign each other vertex to a part $V_i$ in which it sees fewer than $.01b$ members of $G_i$, retaining $G_i\subseteq V_i$. Each assigned point misses fewer than $.052b$ points outside its part, since the total number missed is at most $1.041b$ for $b\ge10^{40}$.

The number of new members of each part is at most $2\epsilon b$. Indeed each misses at least $|G_i|-.01b$ core members while the members of $G_i$ together miss at most $(1+\epsilon)\epsilon b^2$ points with multiplicity outside it. Internal degrees are thus at most $.011b$ for $b\ge10^{40}$.

\topic{Three prescribed objects.}
For the union $D_0$ of the internal graphs of the $V_i$, with matching number $\nu$, we claim
\[
 h+\nu(D_0)\le2 .
\]
Otherwise take three objects, each a high point or an edge of one internal matching. Give one to each of $A,B,C^*$ as an ordinary singleton or pair. No adjacency between different objects is required. Select $k$ core sets avoiding the colours of the chosen edges and each containing at least $b/3$ common neighbours of all the chosen high points. Five failing sets would cost at least $5(2/3-\epsilon)b$ misses, exceeding $3\cdot1.041b$. At most three more colours must be avoided.

Use the other 27 colours as in Section 3. Each free old role needs adjacency to at most one fixed high point or to the ends of one prescribed edge, never both. In the latter case its colour differs from the edge colour. The lists therefore have size at least $.01b$ before removing used vertices. For $Z$ the at most six assigned endpoints cost at most $.312b$ in each reserved set. Since $1/3-.312>.01$, Section 9 with lists of size at least $.008b$ after exclusions embeds $F$, a contradiction.

\topic{Odd $t$.}
One high point could play $z_*$, using the proper 28-colouring of $H$ and $k-1$ pair colours in its neighbourhood. Thus $h=0$. Two disjoint internal edges could play ordinary pairs of $A,B$, with $c_0$ sharing the extra colour of $z_*$. A two-edge path could host $z_*$ at its centre, with one ordinary role each of $A,B$ at its leaves and $c_0$ in the same part. In the disjoint case choose the extra colour away from both edge colours. Place $z_*,c_0$ in that core, both adjacent to the four endpoints. Use 27 colours with repeats for $A,B$ and remove $c_0$ from $C^*$. In the path case take $c_0$ in the path core outside the three points. It needs no edge to any of them. Remove the two leaf roles and $c_0$ from the 27-colour assignment. In either case reserve $k-1$ dedicated colours for the pairs. The fixed endpoints exclude at most $4(.052b)$ points per other core, and each newly fixed core point costs at most $\epsilon b$ more. Section 9 completes the embedding. Thus there is at most one internal edge and $e(G)\le E(n)$.

\section{Even \texorpdfstring{$t$}{t} with \texorpdfstring{$r$}{r} cores}\label{poor2}
With the same assignment suppose $t=2k$. Then $h\le2$. If $h=0$, the endpoints of a maximal internal matching cover $D_0$ so
$e(G)\le T_r(n)+4(.011b)< E(n)$.
This uses $E(n)-T_r(n)=1+\lfloor(n-1)/r\rfloor$.

\topic{Using two pairs of $Z$.}
Two points playing one pair of $Z$ cannot have two common neighbours in a single assigned part if in every other core they have at least $b/4$ common neighbours. Indeed use the two neighbours as the second pair. The other $r-1$ colours accommodate $28$ old colours and $k-2$ pair colours. The two assigned neighbours cost at most $.104b$ choices in each other core. Section 9 supplies all remaining roles. No edge between mates is required.

\topic{Two high points.}
Let $x,y$ be high. All assigned parts are independent. If they have at least $b/4$ common neighbours in each core, the preceding test applies. Otherwise let $G_i$ be a failing core. The number of missed incidences from $x,y$ to assigned points is at most
\[
 1+2(n-2)+T_r(n-2)-E(n)=\lfloor(n-2)/r\rfloor-1\le 1.04b .
\]
At least $(3/4-\epsilon)b$ of these are in $G_i$, so all other cores have at least $.7b$ common neighbours. At most one vertex in $V_i$ sees both centres. Take base parts $V_i\cup\{y\}$ and $V_j$ for $j\ne i$, with $x$ extra. In the enlarged part the combined number of edges from $x,y$ to $V_i$ is at most $|V_i|+1$. Including $xy$ and all possible cross edges therefore gives at most $T_r(n-1)+(n-1)+1=E(n)$.

\topic{One high point.}
Let $x$ be the only high point. Since $\nu(D_0)\le1$, the internal edges form a star or a triangle, allowing an empty star. Indeed any edge avoiding the centre of two incident edges must close their triangle. At most $.011b$ edges are internal since $b\ge10^{40}$, so $x$ misses at most $T_r(n-1)+n-1+e(D_0)-E(n)=e(D_0)-1\le .052b$ other points. In particular the empty case is impossible.

For a star with centre $y\in V_i$, at most one leaf sees $x$, by the two-pair test on $x,y$. Every other core loses at most $.104b$ choices to these points. Consequently the star adds at most one edge more than the number missing from $x$. For a triangle at most one triangle vertex sees $x$, since otherwise $x$ and the third triangle vertex pass the same test. Again its three edges add at most one beyond the missing edges. In either case $e(G)\le E(n)$. This finishes the case $\tau=0$.

\topic{Equality accounting.}
Let $P$ denote the cross capacity of the indicated base on $n-1$ points. With two high points let $H'$ count missing cross edges of the final partition, $c'$ the number of common leaves in $V_i$ and $a'$ the number of points of $V_i$ joined to neither centre. Direct subtraction gives
\[
 E(n)-e(G)=T_r(n-1)-P+H'+(1-\mathbf1_{xy\in E(G)})+(1-c')+a'.
\]
With one high point let $L'$ be the star leaves or the three triangle points, let $H'$ count missing base cross edges and let $m'$ count misses of $x$ outside $L'\cup\{x\}$. Since $e(D_0)=|L'|$, the gap is
\[
 T_r(n-1)-P+H'+1-|N(x)\cap L'|+m'.
\]
In both identities all grouped terms are nonnegative.

\section{The case of \texorpdfstring{$p=r-14$}{p=r-14} cores}\label{rich}
For $\tau=14$ we have $p=k+13$ cores as in \eqref{cores}, including at least $\alpha r$ old rich cells, each with a matching of size at least $\alpha b$.

\topic{Completing a partial placement of $Z$.}
Suppose at most six vertices already represent some entire pairs or the singleton of $Z$, with all required edges among them. Exclude the cores used for these vertices or set aside for their parts, at most two in all. Points outside the cores need not consume a core. Suppose at least 14 cores plus one per remaining pair or singleton are left and every remaining core has at least $\lambda_0 b$ common neighbours of the fixed vertices, where $\lambda_0=10^{-11}$. Then we can embed $F$.

Choose rich cells for $H$ one at a time. With at most 117 previously fixed vertices at most $4\cdot117B/(\alpha b)<500/\alpha$ cells lose more than $\alpha b/4$ points to them. Since $\alpha^2 r>10^4$, select a fresh rich cell passing the test. It has ample matching edges for the next part of Section 3. In the remaining cores the lists for $Z$ still have size at least $\lambda_0 b/2$ after $111\epsilon b$ further losses. Section 9 applies.

\topic{Exceptional points.}
Call a vertex high if it sees at least $\delta b$ points of every core, $\delta=10^{-4}$. No core contains such a vertex. For odd $t$ a single high vertex could play $z_*$, leaving 14 old parts and $k-1$ pairs, which is impossible. For even $t$ there are fewer than $2\cdot10^{10}$ high points.

Indeed independently choose one representative per core. The fractions $a_i$ seen by a high vertex satisfy $a_i\ge\delta/2$ and $\sum(1-a_i)\le 1+3\epsilon$. The chord bound
$-\log a_i\le (1-a_i)\log(2/\delta)/(1-\delta/2)$
gives $\prod a_i\ge10^{-5}$. Among $M=2\cdot10^{10}$ such vertices two have simultaneous success probability at least $10^{-10}/2$. Indeed if $Y$ counts successes, the average over distinct ordered pairs is $\mathbb E[Y(Y-1)]/(M(M-1))\ge (M10^{-10}-1)/(M-1)$ by the second moment inequality. In each core they have at least $10^{-10} b/4$ common neighbours. They can play a pair of $Z$, again impossible.

Keep the $h$ high points separate. Assign the others to $V_i\supseteq G_i$ where they see fewer than $\delta b$ core members. As in Section 14, $|V_i\setminus G_i|\le2\epsilon b$. Thus
\begin{equation}\label{low}
 \Delta(G[V_i])\le.00011 b,\quad
 \max_{v\in V_i}|(V(G)\setminus V_i)\setminus N(v)|\le.00011 b
\end{equation}
by subtracting the misses in $G_i$ from $B$.

\section{Counting the paths blocked by cross nonedges}\label{paths}
For $t=2k-1$ any internal two-edge path would accommodate $z_*$ at the centre and one pair at the leaves. The other $p-1$ cores suffice for 14 old parts and $k-2$ pairs by \eqref{low} and Section 16. Thus all internal graphs are matchings, $h=0$, every part has size at least eight by the size bounds, and $e(G)\le M(n)$.

Suppose $t=2k$. Paths need not be induced. Each $D_i=G[V_i]$ is $C_4$-free, since a cycle hosts two pairs, leaving $k-2$ pairs. Moreover, any two paths of length two in different parts must have a missing cross edge other than the centre-to-centre edge. Otherwise use their centres as one pair of $Z$ and each set of leaves as another. The remaining $p-2$ cores fit $k-3$ pairs and $H$. These tests only involve a bounded number of assigned vertices, so \eqref{low} guarantees the common lists of Section 16.

\topic{Orienting and packing.}
For a $C_4$-free graph of order $v$, counting common neighbours gives
\begin{equation}\label{zara}
 \sum_x \binom{\deg x}{2}\le\binom v2,\qquad
 e\le v(1+\sqrt{4v-3})/4 .
\end{equation}
As $v_i=|V_i|\le(1+3\epsilon)b$, each nonempty subgraph of $D_i$ has minimum degree at most $2\sqrt b$ by the average-degree bound. Orient edges out of a minimum-degree vertex as it is removed. At each vertex pair its incoming edges arbitrarily, forming edge-disjoint two-edge paths with that centre. The leftover graph has maximum degree at most $2\sqrt b+1$, since at most one incoming edge per point remains. Take further edge-disjoint paths greedily until only a matching remains.

Write $q_i$ for the number of paths, $Q_1=\sum q_i$ and $q_*=\max q_i$. For an explicit bound let $a=\lceil 2\sqrt b\rceil$ bound the outdegree and $\Delta_*=\max_i\Delta(D_i)$. The leaf load is at most $a+(a+1)$ and the total load at most $\Delta_*$ by edge disjointness. A blocking edge must have a leaf at one end. Summing the two possible orientations, the number of path pairs it can block is at most
\[
 L_b=\max\{1,2(2a+1)\Delta_*\}\le.0011 b^{3/2}.
\]
Writing $X_1$ for the missing edges between different $V_i$, we obtain
\[
 X_1 L_b\ge\sum_{i<j}q_iq_j\ge Q_1(Q_1-q_*)/2.
\]
If $Q_1\ge4L_b$, this gives $2Q_1-X_1\le2q_*$. Otherwise $2Q_1<8L_b$. In all cases, with $v_i=|V_i|$,
\begin{equation}\label{one}
 \sum_i e(D_i)-X_1\le\sum_i\lfloor v_i/2\rfloor+2Q_1-X_1,
 \qquad 2Q_1-X_1\le\max(8L_b,2q_*).
\end{equation}
Here the floors come from the remaining matchings. Counting only cross edges with at least one leaf is essential.

\section{Concentration in one part}\label{conc}
For $s\ge8$ there is a $C_4$-free graph with at least $s^{3/2}/24$ edges. Choose the largest power of two $q$ with $2q^2\le s$, and take the incidence graph of points and nonvertical lines over $\mathbb F_q$ in dimension two, padding by isolates. Two points lie on at most one such line and there are $q^3$ incidences. The bound follows from $8q^2>s$.

Take $j$ with $q_j=q_*$. In \eqref{M} use the actual sizes $v_i$, adding all $h$ high points to $j$. The increase in possible cross edges over the assigned graph's cross capacity is $h(n-h-v_j)$. The high points in the original graph add at most $h(n-h)+\binom h2$ edges. Use the incidence construction on $v_j$ points and matchings elsewhere. Since $e(G)\ge M(n)$, \eqref{one} gives
\[
 2Q_1-X_1\ge v_j^{3/2}/24-\lfloor v_j/2\rfloor-hv_j-\binom h2
 >.03b^{3/2}.
\]
Here $(1-\epsilon)b\le v_j\le(1+3\epsilon)b$, $\sqrt b\ge10^{20}$ and $h<2\cdot10^{10}$. This exceeds $8L_b$, so $e(D_j)\ge2q_j>.03b^{3/2}$.

\topic{Other parts.}
For $U\subseteq V_j$, write $d=\sum_{v\in V_j}|N(v)\cap U|$. Counting pairs in $U$ with a common neighbour gives $d^2\le v_j(|U|^2+d)$ by Cauchy. Thus at most $v_j+\sqrt{v_j}|U|$ internal edges touch $U$. A two-edge path in any other part sees in common all but $(3\cdot.00011+2\epsilon)b<.0004 b$ points of $V_j$ even when restricting to $G_j$. The loss is below $.001b^{3/2}$, leaving a path there, contrary to Section 17. Hence all other parts induce matchings.

\topic{High points.}
If $x$ is high, let $U=N(x)\cap G_j$. No member of $G_j$ can have two neighbours in $U$. Otherwise these three vertices and $x$ give a four-cycle hosting two pairs of $Z$, and the other cores have common lists of size at least $(\delta-3\epsilon)b$ by \eqref{cores}. Thus at most $|G_j|$ edges within the core touch $U$. All internal edges touching the rest $V_j\setminus G_j$ number at most $v_j+2\epsilon b\sqrt{v_j}$.

Use the same comparison sizes again. Keep $D_j-U$, put a disjoint incidence construction on $U$ and isolate the $h$ new points internally. This is $C_4$-free. Completing cross edges and matchings gives an improvement of at least
\[
 \delta^{3/2}b^{3/2}/24-|G_j|-v_j-2\epsilon b\sqrt{v_j}-hv_j-\binom h2>0 .
\]
This contradicts $e(G)\ge M(n)$. Thus $h=0$ and $e(G)\le M(n)$, proving Theorem B. \hfill$\square$

\section{The lower range and the last exception}\label{threshold}
\topic{Strict dominance below the transition.}
For $r\ge R_*$ we have the following direct consequence of Theorem B.
\[
 \boxed{\quad A_*r^{3/2}\le n\le rp/14-2r
   \quad\Longrightarrow\quad \ex(n,F_K)=M(n)>E(n).\quad}
\]
Indeed the balanced matching construction, $T_p(n)\ge(1-1/p)n^2/2-p/8$ and $E(n)\le T_r(n)+n/r+1$ give
\[
 M(n)-E(n)\ge \frac n2\left(1-\frac{14n}{rp}\right)-\frac{5p}{8}-\frac nr-1.
\]
The right side is concave in $n$. At the left endpoint $14n/(rp)<1/2$ while $n>100r$, so it is positive. At the right endpoint the first term equals $r-28r/p$, and $5p/8+n/r+1<.71r$. Thus throughout this interval every extremizer belongs to the second family by Section 20. In particular for even $K$ the extremal number here is computed by balancing the $p$ sizes and inserting maximum matchings. For odd $K$ it is still necessary to optimize the size of the distinguished part in \eqref{M}.

\topic{Theorem C.}
Write $D(n)=M(n)-E(n)$ in this section only. Suppose $r\ge R_*$ and $n\ge A_*r^{3/2}$. Then
\[
 n<n_0(K)\implies D(n)\ge0,\qquad
 n\ge n_0(K)\implies D(n)\le0.
\]
For even $K$ there is equality exactly at $n_0(K)$. For odd $K$ every tie obeys
\[
 |n-n_0(K)|\le r+2.
\]
In addition, for odd $K$ we have the exact test
\[
 \boxed{\quad n<n_0(K)\quad\Longleftrightarrow\quad
         \max_{0\le i\le r+1} D(n+i)>0 .\quad}
\]
The maximum is over integers. Moreover, if $D(n-1)\le0<D(n)$ in this range with $n-1\ge A_*r^{3/2}$, then $n=n_0(K)-1$ and $D(n)=1$. This is a monotone test using the values of $\ex(z,C_4)$ in \eqref{M}. It does not assert that $D$ is monotone or that there is just one tie for odd $K$.

\topic{A further conclusion for odd connectivity.}
Among odd $K\le X$ with $r\ge R_*$, at most $60\sqrt X$ admit any tie in $A_*r^{3/2}\le n<n_0(K)$. We prove this at the end of this section by comparing the special parts for two different connectivities.

\topic{Why a permanent threshold is needed.}
The lower interval supplies a whole range of failures of the eventual formula. To locate the last failure, a comparison at two consecutive orders is insufficient. For even $K$ we use forward differences. For odd $K$ we bound the size of the distinguished part, then study deletions from an optimizing construction. Throughout, conclusions about graphs are restricted to integer orders.

Apply Theorem B from $A_*r^{3/2}$ onwards. For $r\ge R_*$ we have $A_*r^{3/2}<r^2/30$.

\topic{Even $K$.}
Write $r=28m+j$ with $1\le j\le28$, and $n_*=2mp+jm-2=(2m-1)r+j+jm-2$. For $m\ge5$ the remainders $jm-2$ and $j+jm-2$ are strictly between zero and the respective moduli $p,r$. The missing edge counts for $M(n_*)$ and $T_r(n_*)$ are respectively
\[
 2m(m-1)p+2m(jm-2),\qquad
 r(2m-1)(m-1)+(2m-1)(j+jm-2).
\]
The second is two larger, so $M(n_*)=E(n_*)+1$. By discrete convexity of $f$, the forward difference of $M-E$ at $n$ is
\[
 \lfloor n/r\rfloor-2\lfloor n/(2p)\rfloor .
\]
It equals $-1$ at $n_*$. It stays nonpositive up to $2(m+1)p$ since $2(m+1)p=(2m+1)r+j-28\le(2m+1)r$. At and beyond this breakpoint $n/p-n/r\ge28(m+1)/r\ge1$, so the difference remains nonpositive. This gives $n_0(K)=n_*+1$. In particular $n_*\ge (r-28)(r-14)/14-2>r^2/30$ for $r\ge R_*$ and $n_*=r^2/14+O(r)$, so the entire comparison lies above the starting scale of Theorem B.

\topic{Odd $K$.}
The asymptotic $\ex(s,C_4)=(1/2+o(1))s^{3/2}$ follows from \eqref{zara} and the orthogonal polarity construction \cite{FS}. By the prime number theorem the least prime $q\ge\sqrt s$ satisfies $q\sim\sqrt s$. Join distinct orthogonal one-dimensional subspaces of $\mathbb F_q^3$. Two points have at most one common neighbour, degrees are $q$ or $q+1$, and retaining any $s$ of the $q^2+q+1$ points loses $o(q^3)$ edges. Thus when $b\sim r/14$, balanced sizes in \eqref{M} give
\begin{equation}\label{den}
 M(n)\ge T_p(n)+n/2+(1/2-o(1))b^{3/2},
\end{equation}
as $n/p\sim b$ and rounding and matching losses are $O(r+b)$.

Set $w=r/14$. For fixed $0<\lambda<1$ let $n=\lfloor pw+\lambda w^{3/2}\rfloor$. Then $b\sim w$ and \eqref{den} gives
\[
 M(n)-E(n)\ge n/2-n^2/(2pw)+(1/2-o(1))w^{3/2}
 =\big((1-\lambda)/2+o(1)\big)w^{3/2}.
\]
Here the rounding and the extra contribution $E(n)-T_r(n)$ are $O(w)$. For the converse consider any sequence of exceptions with $n\ge pw$, and put $v=n/p$. For an optimizing special size $z$ in \eqref{M}, we have $\sum_i s_i^2\ge n^2/p+p(z-v)^2/(p-1)$ by Cauchy, whence
\[
 0<M(n)-E(n)\le n/2-n^2/(2pw)+\ex(z,C_4)
     -\frac{p}{2(p-1)}(z-v)^2+O(r).
\]
The first two terms sum to $-v(n-pw)/(2w)\le0$. Thus $(z-v)^2=O(z^{3/2}+r)$ and $z\sim v$. Indeed $z\ge2v$ is impossible for large $r$ since $v\ge w=r/14$. Now divide by $v^2$ to get convergence, without any upper restriction on $n/r^2$. By \eqref{zara} we get $n-pw\le(1+o(1))w\sqrt v$. Dividing by $p$ gives $v-w=O(\sqrt v)$, hence $v\sim w$. This bounds every such exception. Together with the lower construction it proves the odd formula. Since $r=K/2+O(1)$ both cases give Theorem A. \hfill$\square$

\topic{Proof of Theorem C for even $K$.}
The forward difference at $n_*+1$ is still $-1$ since $2mr-n_*=(28-j)m+2\ge2$. Thus all orders after $n_*+1$ have $D<0$. On $[2mp,n_*]$ the forward difference is $-1$, so $D(2mp)=jm-1$. In the preceding interval $[2(m-1)p,2mp)$ it is nonpositive until $(2m-1)r$ and then equals one for $j$ steps. Thus $D$ there is at least $(m-1)j-1>0$. Since $rp/14-2r-2(m-1)p=jp/14-28>0$, the strict lower range covers everything earlier under consideration.

\topic{Odd $K$. Control of the special size.}
Suppose $n\ge pw-2r$ and $D(n)\ge0$. Choose an optimizing construction for $M(n)$, with special size $z$ and balanced ordinary sizes. Put $v=n/p$, $b=n/r$. The Cauchy estimate above, now with rounding error at most $r/8$ from $T_r(n)$, gives
\[
 (z-v)^2\le2z^{3/2}+3r.
\]
Indeed $n(1-n/(pw))/2\le r$, and $\ex(z,C_4)\le z^{3/2}$. Since $r\le15v$ and $v>10^{30}$, first $z<2v$ and then $|z-v|\le .01v$. All sizes exceed ten. Deleting any one vertex gives a graph bounded by $M(n-1)$ since the internal restrictions persist.

\topic{A positive value after a nonpositive one.}
Suppose $D(n)>0$ and $D(n-1)\le0$. Write $n-2=ra+h$ with $0\le h<r$ and put $L=a+1$. Write $\mu(n)=\binom n2-E(n)$. Then $\mu(n)-\mu(n-1)=a$. A vertex missing $d$ other vertices therefore gives
\[
 D(n-1)\ge D(n)+d-a .
\]
For each vertex its slack $L-2-d$ is at least $D(n)-1$. Summing and using $\mu(n)=r\binom a2+(h+1)a-1$ gives
\[
 n(D(n)-1)\le n(L-2)-2(\mu(n)-D(n))=2D(n)-hL.
\]
Thus $D(n)=1$, $h=0$ and total slack is two. Every ordinary part must have even size $L$. Indeed its size $u$ is at most $L$ by $d\le L-2$. For $u<L$ the total slack there is $u(L-u)-(u\bmod2)>2$. For odd $u=L$ the unmatched point violates the bound on $d$.

Delete $r+2$ vertices from ordinary parts, taking the endpoints of one matching edge per part in succession and recording each individual deletion. If $r$ is odd we stop after the first endpoint of the last edge. This is possible since $2(p-1)>r+2$. The missing count drops by $L-2$ at each step. The quantity $\mu$ drops by $L-1$ once, $L-2$ for the next $r$ steps and $L-3$ once. Hence
\[
 D(n-i)\ge0\ (1\le i\le r+1),\qquad D(n-r-2)>0.
\]

\topic{Stepping backwards.}
Start at the last positive order $n_0(K)-1$, which exists in the stated range by the strict lower interval, Theorem B and Appendix A. From every positive order above $pw-2r$ go back one step if the preceding value is positive. Otherwise use the $r+2$ steps just proved. Below this range strict positivity is already known down to $A_*r^{3/2}$. Thus no earlier value in the domain is negative, and each order below $n_0(K)$ is followed within zero to $r+1$ steps by a positive value. From $n_0(K)$ onwards no positive value is possible. This proves the sign assertion and the test.

\topic{The local deletion rules.}
Again write $n-2=ra+h$, $L=a+1$. Suppose $n\ge pw-2r$, $D(n)\ge0$ and $D(n-1)\le D(n)$. Thus every vertex misses at most $a$ other points. Since their missing counts sum to $n(a-1)+hL-2D(n)$, at least $hL-2D(n)$ vertices miss exactly $a$ others. The ordinary parts have mean size
\[
 u=\frac{n-z}{p-1}=\frac nr+\frac vw-\frac{z-v}{p-1}\ge \frac nr+.99.
\]

Indeed $v\ge r/14-2r/p$ and $u-n/r\ge v(14/r-.01/(r-15))>.99$. Also $n/r\le L+1/r$ gives $z\le1.01v<1.02L$.

If $a$ is even, ordinary sizes are at most $a+2$. An ordinary part of size $a+2$ supplies two deletions, the endpoints of a matching edge, each removing $a$ missing pairs. One of size $a+1$ supplies one such deletion by taking its unmatched point. Thus there are at least $(u-a)(p-1)\ge(.99+h/r)(r-15)>h+2$ successive such deletions. Since $\mu$ drops by $a$ for the first $h+1$ steps and by $a-1$ in the next,
\[
 D(n-h-2)>D(n).
\]

If $a$ is odd, the unmatched point rules out ordinary size $a+2$. Hence each ordinary size is at most $L$, and none of its members misses $a$ points. Since $u\ge L-.01$, at least $.99(p-1)$ ordinary parts have even size $L$. Suppose $D(n)\le1$. Then $hL-2\le z<1.02L$ forces $h\le1$. If $h=1$, at least $L-2$ special vertices miss $a$ points each, and two are adjacent. Indeed deleting the other fewer than $.03z$ vertices of this special graph costs at most $z+.03z^{3/2}$ edges by Section 18, while it has at least $z^{3/2}/24$ edges. Deleting the two adjacent vertices first gives $D(n-2)\ge D(n)$.

\topic{Localizing all ties.}
For any tie $n$ there is a positive value among the preceding $r+3$ orders. We may assume $D(n-1)\le0$ and apply the deletion rules. Only odd $a$ remains. For $h=0$ delete $r+3$ vertices from full ordinary parts by the same matching procedure as above. For $h=1$ delete the two special vertices just found, then $r+1$ vertices from full ordinary parts. Each initial special deletion removes $a$ missing pairs, each ordinary deletion removes $a-1$. The total drop of $\mu$ over these $r+3$ steps is one less in either case. Thus $D(n-r-3)>0$. In all cases $n\le n_0(K)+r+2$.

For the other direction let $m<n_0(K)$ be a tie and $n$ the first subsequent positive order. By the backward test $n\le m+r+1$. We have $D(n)=1$, $h=0$ and $a$ odd. A value $D(n+1)\ge2$ is impossible, since $\ell=n+1$ would satisfy $\ell(D(\ell)-2)\le 2D(\ell)-L$ by the same slack count with $D(\ell-1)=1$. If $D(n+1)=1$, the two special deletions give $D(n-1)\ge1$, a contradiction. Hence $D(n+1)\le0$, and $D(n+2)\ge0$ is impossible by the case $h=2$ of the deletion rules and the upjump calculation. By the sign assertion this implies $n_0(K)=n+1$. The argument also proves the assertion on a rise from a nonpositive value, since that case starts with the tie at $n-1$. We obtain $m\ge n_0(K)-r-2$, proving the symmetric tie bound. \hfill$\square$

\topic{An arithmetic consequence.}
For an exceptional rise the ordinary parts are full even parts of order $L$, with $n=r(L-1)+2$. Thus $z=n-(p-1)L=15L-r+2$. In the special graph all vertex degrees are at least $z-L+1$, with total excess just two, since all ordinary vertices have zero slack. In particular the rise requires a nearly regular extremal four-cycle-free graph at this specific order. We do not assume that such a rise occurs.

\topic{Computing the odd threshold.}
With access to the relevant four-cycle extremal numbers, the test in Theorem C permits a search for the first false value. Starting at $\lceil A_*r^{3/2}\rceil$, double the order until the test fails, then use binary search. Each evaluation involves at most $r+2$ orders. For each such order \eqref{M} only requires optimizing the special size since the other sizes can be balanced. The test does not require a formula for future increments of $\ex(z,C_4)$.

\topic{Sparsity of an exceptional rise.}
Among odd connectivities $K\le X$ with $r\ge R_*$, at most $60\sqrt X$ can have a rise from a nonpositive value to a positive one in the range of Theorem C. Thus for all but $60\sqrt X$ of these connectivities, $D(n)>0$ at every order in the range below $n_0$. This does not preclude ties after $n_0$.

Indeed suppose a rise occurs at $n$. Write
\[
 A=L-2,\quad q=14A+31-r,\quad z=A+q+1,\quad m=p-1=r-15 .
\]
Here $A$ is an even integer and $n-1=r(A+1)+1$. The preceding degree count gives
\[
 2\ex(z,C_4)=zq+2 .
\]
In particular $\sqrt A/13\le q\le 2\sqrt A$ for large $A$. For the lower bound use Section 18 to get $q\ge\sqrt z/12-2/z>0$, so $z>A$. Here $A>10^5$ since $n\ge pw-2r$ and $n=r(A+1)+2$. For the upper bound choose a vertex of degree at least $q+1$. At least $(q+1)(q-1)$ nonreturning walks of length two start there. Their endpoints are distinct by four-cycle freeness. Hence $q^2\le z=A+q+1$.

Define $g_A(s)=\ex(s,C_4)-(s-A)(s-A-1)/2$. Then
\[
 2g_A(z)=Aq+2,\qquad
 2g_A(s)\le Aq+2+4\max(0,z-1-s)\quad(|s-z|\le A/2).
\]
To see the inequality, at order $n-1$ try special size $s$, leaving $m(A+2)+z-1-s$ ordinary points. For $c=A^2/2+A$, the loss of the balanced ordinary parts is
\[
 A(n-1-s)-mc+2\max(0,z-1-s).
\]
This follows from the successive slopes $A$ and $A+2$ on the intervals $[A,A+2]$ and $[A+2,A+4]$, since $m>A$. The missing count for $E(n-1)$ is $rA(A+1)/2-1$. Substitution into $D(n-1)=0$ proves the claim.

\topic{Spacing of the possible rises.}
Take two such connectivities with $A_1\le A_2$. Set $d=A_2-A_1$ and $h=q_2-q_1$. Suppose $0\le d<\sqrt{A_1}/20$. The bounds on $q_i$ imply $|z_2-z_1|\le A_1/2$. Use $z_2$ as a trial size at the first order and $z_1$ at the second. Expanding the two squares in $g$ gives
\begin{align*}
 A_1h-d(q_2+d+1)&\le 4\max(0,-d-h-1),\\
 -A_2h+d(q_1-d+1)&\le 4\max(0,d+h-1).
\end{align*}
If $h\ge1$, the first inequality gives $A_1\le d(q_2+d+1)<A_1$, since $q_2\le3\sqrt{A_1}$. If $h\le0$, the second gives $-A_2h+d(q_1-d+1)\le4d$. But $q_1>d+3$, forcing $d=h=0$. In this case $r$ agrees, and odd $K$ is determined by $r$.

Thus distinct possible rises are separated in $A$ by at least $\sqrt{A_1}/20$. List the values in increasing order, starting at $i=1$. Inductively $3600A_i\ge i^2$, since
\[
 3600(A_{i+1}-A_i)\ge180\sqrt{A_i}\ge3i\ge2i+1 .
\]
Also $A_i\le K_i=2r_i-51\le X$ by the bounds on $q_i$. This gives the stated count. In the absence of a rise a tie below $n_0$ is impossible by the backward test. This proves the extra sign claim. \hfill$\square$

\topic{Asymptotic spacing.}
At a rise, the asymptotic four-cycle bound gives $q_i\sim\sqrt{A_i}$. For $d=O(\sqrt{A_1})$ the trial sizes still obey $|z_2-z_1|\le A_1/2$. The same comparison strengthens the spacing to
\[
 A_2-A_1\ge\left(\frac{\sqrt5-1}{2}-o(1)\right)\sqrt{A_1}
\]
for distinct possible rises in increasing order of $A$. Indeed for $d=O(\sqrt{A_1})$ and $h\ge1$ the first inequality implies $1\le(d/\sqrt{A_1})(1+d/\sqrt{A_1}+o(1))$. When $h\le0$, the second gives $d\ge q_1-3$. The conclusion follows in both cases.

In particular, with $c=(\sqrt5-1)/2$, consecutive square roots $\sqrt{A_i}$ are separated by at least $c/2-o(1)$, by taking square roots of $A_{i+1}\ge A_i+(c-o(1))\sqrt{A_i}$. Since $K_i=28A_i+11-2q_i$, the count is at most
\[
 \left(\frac{2}{c\sqrt{28}}+o(1)\right)\sqrt X .
\]
This estimate applies also when only finitely many rises occur. Appendix F gives a finite example outside the stated range.

\newpage
\section{Consequences and scope}
\topic{Structure at equality.}
For $r\ge R_*$ and $n\ge A_*r^{3/2}$, every extremal graph belongs to a maximizing family described below.
\begin{itemize}
\item On the $E$ side, for odd $t$ use a balanced $r$-partite graph and one internal edge. For even $t$ take balanced base sizes on $n-1$ vertices and enlarge one part by one vertex. Fill all cross edges. Inside the enlarged part use either the triangle construction of Section 3 or two adjacent centres with all other points independent leaves, one common and the rest joined to precisely one centre.
\item On the $M$ side, take any maximizing size vector in \eqref{M}, all cross edges and maximum matchings in the ordinary parts. The distinguished part has a maximum matching for odd $t$ and an extremal $C_4$-free graph for even $t$.
\end{itemize}
An extremizer cannot admit a first pruning step. This would produce positive excess, and the same pruning proof starting at equality would give a contradiction. Hence \eqref{min} holds directly. In Sections 14--15 equality forces all cross edges and balance of the base sizes. With two high points, equality requires the centre edge, exactly one common leaf and no uncovered leaf. With one high point and a star, exactly one leaf must see that point and all its misses must be other leaves of the star. With a triangle exactly two of its vertices must be missed. These are the listed possibilities. The double star avoids $F$ by the same three tests as the triangle in Section 3. In Sections 17--18 equality forces the stated internal maxima and every cross edge.

\topic{Interpretation.}
In the odd-$K$ formula the term of order $K^{3/2}$ comes from a single four-cycle-free part. The matching contribution accounts for the change of leading behaviour. The results do not identify the smallest $K$ for which the two-candidate formula holds or the full consecutive interval ending at the global maximum. The minimum saturation results of \cite{Song} motivate this family. None of Theorems A--C uses them.

\topic{Further questions.}
Can the two alternatives exhaust the maximum already at orders linear in $r$? The lower bound in Section 1 concerns the permanent validity of $E$ alone. It does not preclude such an improvement. For odd $K$ it would also be useful to decide whether ties strictly before the threshold occur for arbitrarily large $K$. Appendix F concerns only the numerical candidates at one smaller connectivity.

\topic{Verification and use of AI.}
OpenAI ChatGPT and Codex were used extensively for mathematical development, proof checking, drafting, programming and formalization. The mathematical arguments are given in the text. The accompanying Lean project verifies selected lemmas, including a capacity obstruction and the integer comparisons for the lower witness. Appendix H describes the precise link to extremal sequences and the weaker lower bound checked in Lean. The full structural proof and Theorems A--C have not been formalized. The finite searches are supplementary.

\newpage
\appendix
\section{Finiteness at each fixed connectivity}\label{fixed}
Here $K\ge9$ and hence $r$ are fixed. We prove the existence of the threshold independently of the size assumptions of Theorem B. All limits in this appendix are in the graph order.

\topic{A uniform estimate.}
Every $F$-free graph on $m$ vertices has $o(m^{r+1})$ ordered cliques of size $r+1$. Otherwise, with $r+1$ independent uniform vertices, the probability of obtaining such a clique would be bounded below along a sequence. Replacing one coordinate by four independent choices and requiring success for all four preserves at least the fourth power of the original probability, by conditioning on the other coordinates and applying Jensen. Doing this successively in all $r+1$ coordinates
and excluding collisions at cost $O_r(1/m)$ would produce $K_{r+1}(4)$, contrary to Section 3.

Here is the fixed-index partition argument \cite{Fur}. If there are at most $t^{d+1}$ ordered $(d+1)$-cliques, the vertices can be split into $d$ sets of sizes $w_i$ with total internal edge count $I$ satisfying
\[
 e(G)+I\le\sum_{i<j}w_iw_j+2dtm .
\]
For $d=1$ use $2e(G)\le\min(t^2,m^2)$. Otherwise discard vertices having more than $t^d$ ordered $d$-cliques in their neighbourhood. At most $t$ vertices are discarded by counting first vertices, also when $t=0$. In the remaining graph take a maximum-degree vertex with neighbourhood $U$, and put $W$ equal to its complement in the remaining set. Then $e(U,W)+2e(W)\le |U||W|$ by summing degrees in $W$. Apply induction on $U$, use $W$ as the last part and add back the discarded vertices at cost at most $2tm$. Empty sets are allowed and an empty remaining graph is immediate. Thus with $d=r$ and $t=o(m)$ the root of the ordered count, $e(G)+I\le\sum_{i<j}w_iw_j+o(m^2)\le T_r(m)+o(m^2)$.

These estimates are uniform over graphs at a given order, as is seen by applying the arguments to a maximizing sequence. In particular the positive part of $\ex(m,F)-E(m)$ is $o(m^2)$.

\topic{Pruning with vanishing error.}
Suppose there are arbitrarily large $N$ with an $F$-free graph of size greater than $E(N)$. Write
\[
 \eta_N=\max_{\lfloor N/2\rfloor\le m\le N}
 \frac{(\ex(m,F)-E(m))_+}{N^2},\qquad
 \xi_N=\sqrt{\eta_N}+N^{-1/3}.
\]
Both tend to zero. At current order $m$ remove any vertex missing more than $m/r+\xi_N m$ points, counting itself. Since
$E(m)-E(m-1)\ge m-1-(m-1)/r$,
each removal gains more than $\xi_N m-1$ in excess. Reaching $\lfloor N/2\rfloor$ would gain at least $\xi_N N^2/8>\eta_N N^2$ for large $N$. At the stopping order $n$ we thus have positive excess and at most $(1+o(1))b$ misses per vertex, with $b=n/r$.

\topic{Producing the cores.}
Apply the partition estimate again at order $n$. As $e(G)> E(n)\ge T_r(n)$, it gives $I=o(n^2)$ and $\sum_i(w_i-b)^2=o(n^2)$. Put $\theta=\sqrt{I}/n+n^{-1/3}$. Delete from the parts all points of internal degree greater than $\theta n$, losing at most $2I/(\theta n)=o(n)$ points. The remaining sets have sizes $(1+o(1))b$ and maximum internal degrees $o(b)$ because $r$ is fixed. Subtracting the internal misses from the total gives $o(b)$ misses outside each set per member.

For fixed $r$ these errors eventually meet \eqref{cores}. Sections 14--15 then apply using $b\to\infty$. Their list argument needs $b\to\infty$, the core estimates and at most $1.041b$ misses. The choice of $k$ reserved colours can avoid seven forbidden colours since $r-k=27$. The tests with two pairs have $k\ge3$. Hence $e(G)\le E(n)$, a contradiction. The lower bound in Section 3 applies eventually. This proves $n_0(K)<\infty$.

\section{How much can two parts hide?}\label{local}
The path condition in Section 17 has a sharp local consequence. It also admits counterexamples to a tempting linear estimate. In this appendix $P,Q$ are two disjoint parts with $C_4$-free internal graphs, and $m$ is the number of missing cross edges. Suppose each pair of internal paths of length two, one per part, has a missing cross edge other than the centre-to-centre edge. Write $s(P)=e(G[P])-\lfloor |P|/2\rfloor$ and likewise for $Q$. Set $\ex(0,C_4)=0$.

\topic{Proposition.}
For each $m\ge0$, the best possible bound independent of the part sizes is
\[
 \boxed{\min\{s(P),s(Q)\}\le \ex(m,C_4)+\lceil m/2\rceil.}
\]
Call a vertex clean if it misses no point across the cut. If each side had a vertex with two clean neighbours on its own side, the resulting paths would contradict the hypothesis. Thus on one side, say $Q$, each vertex has at most one clean neighbour. Let $D$ be its $d\le m$ nonclean points and $W=Q\setminus D$. There are at most $d$ edges between $D$ and $W$, and $W$ induces a matching. Thus
\[
 e(G[Q])\le \ex(d,C_4)+d+\lfloor |W|/2\rfloor.
\]
Subtract $\lfloor(d+|W|)/2\rfloor$ and use monotonicity.

\topic{Sharpness.}
For $m\ge1$ let $S=\ex(m,C_4)+\lceil m/2\rceil$, $L=\lceil S/2\rceil$. In $P$ join a centre $u$ to the endpoints of $L$ disjoint edges. In $Q$ start with an extremal $C_4$-free graph on $m$ points $Y$ and attach a private path $y a_y b_y$ to each $y\in Y$. Either part may be padded with disjoint isolated edges. Delete precisely the $m$ cross edges from $u$ to $Y$. Every path in $P$ uses $u$, and every path in $Q$ has a leaf in $Y$ because each point has at most one neighbour outside $Y$. Both internal graphs are $C_4$-free. We get $s(P)=2L$ and $s(Q)=S$. For $m=0$ take two matchings. This proves sharpness. \hfill$\square$

\topic{A test at quadratic order.}
For large $m$, pad to sizes $2m^3+1$ and $2m^3+(m\bmod 2)$ respectively. Add $p-2$ matching parts of order $2m^3$ with all further cross edges, for $p=28m^3$, $K=2p-23$ odd. Then $n/r^2\to 1/14$ and internal maximum degrees are $O(\sqrt b)$. Yet the missing cross edges number only $m=o(S)$. This disproves the proposed local inequality $m\ge\min(s(P),s(Q))$ even on this scale.

Move $u$ to $Q$. The new $P$ is a matching and $Q\cup\{u\}$ is $C_4$-free since no old point has two neighbours outside $Y$ in $Q$. Completing all new cross edges gives an $F$-free graph by Section 2. In particular the example was already $F$-free, and it has strictly fewer edges than $M(n)$ since $u$ missed the padding of $P$. The local obstruction does not contradict Theorem B.

\section{A fixed-size comparison and its limits}\label{cuts}
Even replacing one internal graph by an extremal $C_4$-free graph at its current order need not compensate for the other part being reduced to a matching. We give an elementary example and explain the role of the partition.

\topic{Seven vertices on each side.}
Take three triangles sharing a centre $u$ and otherwise disjoint in $P$. In $Q$ take a triangle $Y$, attach one private leaf at each of its vertices and extend one of the three pendant edges by a further edge. Include all cross edges except the three from $u$ to $Y$. As in Appendix B, every path in $P$ uses $u$, and every path in $Q$ has a leaf in $Y$. The total number of edges is
\[
 49+9+7-3=62>49+\ex(7,C_4)+3=61.
\]

Here is a short verification of $\ex(7,C_4)=9$. The first part realizes nine edges. For the upper bound, a vertex of maximum degree $d\ge4$ has a matching in its neighbourhood, and each vertex outside its closed neighbourhood sees at most one neighbour of the vertex. The total is then at most
\[
 d+\lfloor d/2\rfloor+(6-d)+\binom{6-d}{2}\le9 .
\]
If the maximum degree is at most three and there are at least ten edges, the degrees are six threes and one two. Choose a vertex of degree three not adjacent to the degree-two point. The six nonreturning walks of length two from it end at six distinct points by $C_4$-freeness. In particular every neighbour of the chosen vertex has a neighbour in its neighbourhood. A matching on three points cannot do this.

Move $u$ to $Q$. The new part of order eight is $C_4$-free by the same common-neighbour test as before, and has eleven edges. The part of order six has three matching edges. All new cross edges are present, giving $48+11+3=62$. These orders illustrate only the local comparison. They are outside the minimum-size constraint in \eqref{M}.

\topic{Arbitrarily large fixed orders.}
Start with the complete join of an extremal $C_4$-free graph on $a+1$ points and a maximum matching on $a-1$ points. Move one point of the former to the latter. Both internal graphs are still $C_4$-free. The original partition precludes any six points missing at most a matching, since it permits at most three plus two. In particular the path condition holds in the new cut. Relative to the best one-special-part construction with sizes fixed at $a,a$, the gain is
\[
 \ex(a+1,C_4)-\ex(a,C_4)-1-\mathbf1_{\{a\ \mathrm{even}\}}.
\]
This is positive infinitely often by superlinear growth. The moved point has internal degree $a-1$, so these particular cuts fail the small-degree assumption of Section 17. Returning to the original partition recovers the candidate. The optimization over sizes in \eqref{M} and the reassignment in Section 18 are both relevant to such comparisons.

\section{Can fewer parts support more special graphs?}\label{fewer}
A different possible competitor uses fewer parts to increase the number that may carry a four-cycle-free graph. The following comparison is valid throughout the domain of \eqref{M}.

\topic{Proposition.}
Let $n\ge8p$, $1\le d<p$ and $q=p-d$. Partition $n$ vertices into $q$ parts of arbitrary sizes, with at most $2d+\eta$ distinguished parts, where $\eta=1$ for odd $K$ and $\eta=0$ for even $K$. Suppose the distinguished parts induce $C_4$-free graphs and all others induce matchings. Cross edges are arbitrary. Every such graph is $F$-free and has strictly fewer than $M(n)$ edges.

Indeed if there are $h$ distinguished parts, the capacity for $A\cup Z$ is at most $2q+h\le2p+\eta=|A\cup Z|-1$. For the edge comparison set
\[
 L=2\lfloor n/(2p)\rfloor\ge8,\qquad c=L^2/2+L.
\]
The matching loss $f(s)$ is at least $Ls-c$, with equality at $L,L+1,L+2$, by its forward differences. Hence the balanced $p$-part construction with matchings has exactly $Ln-pc$ missing edges.

\topic{A bound for each distinguished part.}
We show that the saving relative to the affine lower bound satisfies
\[
 D_L(s)=Ls-c-\binom{s}{2}+\ex(s,C_4)<c/3
 \qquad (s\ge0).
\]
For $s\ge1$ use $\sqrt{4s-3}\le (4s-3+49)/14$, which follows by squaring the difference between $\sqrt{4s-3}$ and 7. Applying \eqref{zara} gives
\[
 \ex(s,C_4)\le (s^2+15s)/14,\qquad
 D_L(s)\le-\frac37s^2+\left(L+\frac{11}7\right)s-c
 \le\frac{(7L+11)^2}{84}-c.
\]
For $L\ge10$ the difference between $c/3$ and the final upper bound is
\[
 \frac{7L^2-42L-121}{84}>0 .
\]
For $L=8$ integrality gives $D_L(s)\le\lfloor1129/84\rfloor=13<40/3$. These cover every possible $L$, as it is even. Also $D_L(0)=-c$.

Summing the losses, we obtain at least $Ln-qc-\sum_{\rm distinguished}D_L(s_i)$ missing edges. Since $h\le 2d+1\le3d$, the sum of savings is strictly less than $dc$, also when $h=0$. The missing count exceeds $Ln-pc$, as claimed. \hfill$\square$

\topic{Scope.}
Only the bound on the number of distinguished parts makes this a comparison for the stated class of graphs. An arbitrary $F$-free graph need not come with such a partition. In particular the condition $n\ge8p$ in this proposition does not establish Theorem B on the linear scale.

\section{Testing cuts inside the allowed size range}
\topic{A nine-by-nine obstruction.}
The size restriction $s_i\ge8$ does not repair the fixed-size argument in Appendix C. On the digits $0,\ldots,9$ take the graph $Y$ with edges
\[
 04,\ 05,\ 07,\ 14,\ 16,\ 18,\ 25,\ 26,\ 29,\ 37,\ 38,\ 39,\ 47,\ 58,\ 69,\ 79 .
\]
Every pair has at most one common neighbour, as is seen from the list. Join $Y$ completely to a matching of four edges. The graph has $80+16+4=100$ edges and contains no $K_3(2)$ by the three-plus-two capacity bound. In particular every cut satisfies the two-path condition of Appendix B.

Move vertex $9$ into the matching part. Both internal graphs now have twelve edges and are $C_4$-free. In the enlarged matching part the new point sees every other point. There are five missing cross edges and $81+12+12-5=100$ edges in total. Yet the best nine-by-nine complete join of a matching and a $C_4$-free graph has only $81+4+13=98$ edges.

For completeness, deleting vertex $0$ from $Y$ gives the lower bound $\ex(9,C_4)\ge13$. For the reverse bound let a maximum-degree vertex have degree $d$. If $d\le3$ the handshake bound suffices. If $d\ge5$ use the matching on its neighbourhood and the at most one edge from each outside point to that neighbourhood, giving at most $8+\lfloor d/2\rfloor+\binom{8-d}{2}\le13$ edges. If $d=4$, the remaining four vertices outside its closed neighbourhood have at most four edges. To reach fourteen they must have four, the neighbourhood must contain a perfect matching, and each outside point must see one matching vertex. The outside four contain a triangle. Its points see distinct matching vertices by the common-neighbour test. Two of those matching vertices are adjacent, giving a four-cycle.

\topic{What this tests.}
The original eight-by-ten partition recovers all 100 edges. Extra matching parts with complete cross edges can be added to this example. Thus even at allowed sizes the optimization in \eqref{M} is essential. The example supplies no excess over the optimized candidate.

\topic{A finite comparison using the two-path condition.}
The following supplementary computation is independent of Theorems A--C. Put $s_i=e_i-\lfloor v_i/2\rfloor$ for the internal surplus and $X_{ij}$ for missing cross edges. For two $C_4$-free parts subject to the two-path condition, the search described below gives
\[
 X_{ij}\ge\tfrac35\min(s_i,s_j)\qquad (3\le v_i,v_j\le9).
\]
For sizes $8,9$ the following upper bounds on $s_i+s_j-X_{ij}$ are attained.
\[
 \begin{array}{c|ccc}
 (v_i,v_j)&(8,8)&(8,9)&(9,9)\\ \hline
 \text{maximum}&7&9&11
 \end{array}
\]
The first two values are obtained using a single special part (see also Appendix F), since $\ex(8,C_4)=11$ and $\ex(9,C_4)=13$. The last is attained by the preceding example.

These finite bounds also test any number of parts of orders eight and nine satisfying the pairwise condition. Ignore nonpositive surpluses. With at least three positive surpluses, a smallest one is covered by its missing cross edges to just two others, by the factor $3/5$. Remove that index and repeat, never reusing a missing edge. At most two positive surpluses remain. For one, use a single special part. For two, the table suffices, using the eight-by-ten construction for two nines. All removed parts may carry maximum matchings. Their cross capacities are unchanged by rebalancing the final two since their combined size stays fixed. Hence such graphs cannot exceed $M(n)$ for odd $K$ with $p$ parts. This conclusion concerns the restricted class only.

\topic{Reproduction.}
The program \texttt{wider12.cpp} extends graphs by one vertex with all possible neighbour sets, excludes four-cycles and takes the smallest adjacency code over permutations within sorted degree classes. This generates every type by induction. For each pair of types, every pair of two-edge paths gives a clause of eight cross edges, omitting the centre pair. A deletion must hit every clause. The program branches on an unhit clause, using disjoint clauses as a lower bound. It only searches for optima below both surpluses, because otherwise the smaller surplus is covered. When both surpluses are positive, each side has a path. The opposite endpoints of the deleted cross edges must meet every path on the other side, giving a further lower bound.

The run covers $1\,570\,878$ unordered pairs of types. Exactly $5\,192$ admit a deletion count below both surpluses. The script \texttt{cuts12.py} rechecks all reported witnesses and computes the bounds. Completeness of the search uses the C++ enumeration.

\newpage
\section{A rise of the odd candidate at finite order}\label{actual}
The upward step considered in Section 19 can occur for the two numerical candidates. At $K=173$ we have $r=112$, $p=98$, and
\[
 \begin{array}{c|rrrrr}
 n&784&785&786&787&788\\ \hline
 M(n)-E(n)&0&0&1&0&-1 .
 \end{array}
\]
In fact $M(n)<E(n)$ for all $n\ge788$. Here $D$ compares the two constructions, regardless of whether either is extremal. In particular $n_0(173)\ge787$ by the lower construction. These parameters lie outside Theorem B. The difference rises from zero to one, so even the sign pattern of strict dominance cannot be recovered from a single comparison at a tie. We do not infer equality in this last bound or a rise at any connectivity covered by Theorem C.

\topic{Small four-cycle bounds.}
These small orders are covered by \cite{CFS}. We give elementary arguments for the bounds used here. Write $e_s=\ex(s,C_4)$. We need
\[
 e_8=11,\quad e_9=13,\quad e_{10}=16,\quad e_{11}\le18,\quad e_{12}\le21,\quad e_{13}\le25.
\]
The graph in Appendix E, with vertices $0,4$ deleted, with just $0$ deleted, or unchanged, supplies the three lower bounds. The upper bound at nine was proved there. At ten, twelve and thirteen, \eqref{zara} guarantees a vertex of degree at most three, three and four, respectively. Thus each bound follows from the preceding one.

At eight, maximum degree $d\ge5$ gives at most $7+\lfloor d/2\rfloor+\binom{7-d}{2}\le11$ edges. For $d=4$, twelve edges require a matching of size two in the neighbourhood, a triangle on the remaining three points, and an edge from each triangle point to a matching vertex. As in Appendix E this gives a four-cycle. For maximum degree at most three, twelve edges require a cubic graph. From each vertex the six nonreturning walks of length two have distinct endpoints, of which at least two are neighbours. Thus every vertex belongs to a triangle. It belongs to only one since its neighbourhood induces a matching. This cannot partition eight vertices.

\topic{Eleven vertices.}
Suppose a four-cycle-free graph has eleven vertices and nineteen edges, deleting excess edges if necessary. Its minimum degree is at least three by $e_{10}=16$. From a vertex of degree at least five there are at least ten nonreturning walks of length two, with distinct endpoints other than the start. The only possibility is degree five with every neighbour reached. Its neighbourhood would then have a perfect matching on five vertices. Thus the degrees are five fours and six threes.

Call the five degree-four points high in this appendix. There is a high--high edge, since $5\cdot4>6\cdot3$. For a high point with $h\ge1$ high neighbours there are $8+h$ distinct endpoints of nonreturning walks of length two, so $h\le2$ and at least three endpoints lie among its neighbours. Its four neighbours therefore induce a perfect matching. The six points outside its closed neighbourhood have at most seven edges. Indeed, on six vertices maximum degree $d\ge3$ gives at most $5+\lfloor d/2\rfloor+\binom{5-d}{2}\le7$ edges, and smaller maximum degree suffices as well. There are $4+h$ edges from the matching to these six points by summing the four degrees. Thus $19\le4+2+(4+h)+7$, forcing $h=2$.

The high points induce either a triangle and two isolates or a five-cycle. In the triangle case each of the three high points has two low neighbours which are adjacent by the perfect matching property. These three pairs are disjoint, since each pair of triangle vertices already has a common neighbour. This leaves only six incidences on low vertices to supply eight edges from the two isolated high vertices. In the cycle case each cycle edge lies in a triangle with a low point by the same matching property. The five low points are distinct, since each has degree three and three neighbours on a five-cycle would include two already sharing a cycle neighbour. These five triangle points exhaust all high--low edges. The sixth low point must see three of them. Two correspond to consecutive cycle edges and already have a common neighbour, again impossible.

\topic{The comparison.}
For every $s\ge8$,
\[
 f(s)\ge8s-40,\qquad \binom{s}{2}-e_s\ge8s-51.
\]
The first follows by the increments of $f$. The second follows from the small bounds through thirteen, then from $e_s\le(s^2+15s)/14$ in Appendix D. Thus $M-E\le\mu(n)-8n+3931$, with $\mu(n)=\binom n2-E(n)$. At $786,787,788$ the bound is attained by taking the special size ten and balancing the others. At $784,785$ the special size can only be eight or nine, giving the first two entries directly. Up to $980$ the upper bound is nonincreasing since $\mu(n)-\mu(n-1)=\lfloor(n-2)/112\rfloor\le8$ there.

For $n\ge980$ put $v=n/98$, a real number. The Cauchy estimate of Section 19 and Appendix D give
\[
 M-E\le 49v-\tfrac{49}8v^2+14+
 \max_{s\in\mathbb R}\{s^2/14+4s/7-(s-v)^2/2\}
 = 49v-\tfrac{49}8v^2+14+v^2/12+2v/3+4/21<0 .
\]
The maximum occurs at $s=(7v+4)/6$. The last expression is $(-1015v^2+8344v+2384)/168$, negative at ten and decreasing thereafter. This proves the table and the strict comparison for every later order. \hfill$\square$
\section{A uniform bound for complete multipartite graphs with pairs}
\label{paircor}
Here $p$ is an independent positive integer, unrelated to $K$. Write $Q_p^+=K_{p+1}(2)$ and let $Q_p^-$ be obtained from it by deleting one vertex. Thus the latter has $p$ pairs and one singleton. Let $M_p^+,M_p^-$ denote the quantities in \eqref{M} with $p$ parts, using respectively one distinguished $C_4$-free part and no distinguished part. 

\topic{Corollary.}
For $p\ge R_*$ and $n\ge A_*p^{3/2}$,
\[
 \ex(n,Q_p^+)=M_p^+(n),\qquad \ex(n,Q_p^-)=M_p^-(n).
\]
In both cases the extremizers are exactly the complete joins in the corresponding construction with optimal sizes and internal edge counts.

\topic{Proof.}
In a matching part at most two roles fit, and in a $C_4$-free part at most three. Thus the constructions have capacity $2p+1$ for $Q_p^+$ and $2p$ for $Q_p^-$, one short in each case. Write $M$ for the relevant candidate. We specify the changes to the preceding proof, using $p$ itself in place of the scale parameter $r$ in Sections 4--13. In particular $b=n/p$ at the stopping order and $\Lambda=10^4\sqrt p/A_*$.

For a $Q_p^\pm$-free graph $G$ the maximum dissociation set in the complement has size at most $2p+1$ in the plus case and $2p$ in the minus case. Indeed restrict to a subset of the forbidden order, then pair its unmatched vertices arbitrarily, leaving at most one singleton. The coarse estimate of Section 4 and $M(m)\ge T_p(m)$ therefore give
\[
 e(G)-M(m)\le \frac{m^2}{2p(2p+1)}+3m/2+p/8.
\]
Also $M(m)-M(m-1)\ge m-1-(m-1)/p$ as before. Hence the pruning from any starting order $N\ge A_*p^{3/2}$ works with at least the previous margins. In the pruning increment the difference of the reciprocals of the two part counts is now zero. Sections 5--8 use only the dissociation bound and the resulting degree and scale estimates, so yield the same large cells.

In Section 9 use the same $S_i$ but omit the richness test and the placement of $H$. Reserve no cells. We need $p+1$ colours, each a pair except for one singleton in the minus case. Thus $g=p-\ell$ with $\ell$ old cells. In fact $2\ell\le s\le2p+1$ by disjointness of the anchor pairs, so $g\ge0$. The same size estimate gives $g\le10^{3011}\Lambda$, so $6g+6<p$. Make the provisional assignments and perform the greedy steps starting with no fixed roles. With $j$ steps using $u$ parts and $f$ skipped lists, the number of colours already supplied or available is
\[
 u+j+\ell-u-f=p-d,\qquad d=g+f-j .
\]
Use the same upper bound $L=222\beta+12j\theta$ on losses in units of $b$ even though the initial loss is zero. Hence $d\ge0$ and the stopping argument is unchanged. Whenever $p+1$ full pairs are obtained we may drop one vertex in the minus case.

\topic{Recovering the missing parts.}
Use \eqref{ledger} with $\sigma=1$, since the matching left by the path removal has at most $n/2$ edges. The balanced matching construction bounds the ordered missing count by $n^2/p-n+5p/4$, using $\sum_i s_i^2\le n^2/p+p/4$ and $2\sum_i\lfloor s_i/2\rfloor\ge n-p$. Thus
\[
 P(x)-2 Z_0\ge p-\ell-2\cdot10^{-950}(1+j)-5p/(4b^2),
\]
which suffices for \eqref{budget}. Sections 10--12 are independent of the forbidden graph. For Section 13 the remaining common neighbourhood is admissible at index $d$, since $p-d+d+1=p+1$ pairs suffice. The same conditional estimates yield $j=f=0$ and supply $g$ additional cores. Thus there are $p$ cores satisfying \eqref{cores}, without a richness requirement.

\topic{Completing the partition.} To use Section 16, after prescribing at most six points as whole colour classes, allocate one unused core per remaining class when its common list has at least $10^{-11}b$ points. The list rule suffices directly, with no old roles. In the minus case a high point would serve as the singleton, leaving $p$ pairs for the $p$ cores. An internal path of length two supplies the singleton at the centre and a pair at its leaves, leaving $p-1$ pairs for the other cores. Thus there are no high points and the assigned parts induce matchings.

In the plus case the two simultaneous high points of Section 16 would supply one pair and leave $p$ pairs. Hence $h<2\cdot10^{10}$ and \eqref{low} holds. A four-cycle in one assigned part supplies two pairs and leaves $p-1$ pairs. Two linked paths in different parts supply three pairs and leave $p-2$ pairs. These are exactly the numbers of remaining cores. This also applies to the four-cycle through a high point in Section 18, where the other three vertices lie in one core. Thus the path count and the concentration and replacement arguments of Sections 17--18 apply verbatim. There are no high points and all but one part induce matchings, while the remaining part is $C_4$-free.

In either case $e(G)\le M(n)$ at the stopping order, ruling out positive initial excess. Starting at equality, no first deletion was possible, since it would have given positive excess. The parts all have size at least eight by the core size bound. Equality therefore requires optimal sizes, all cross edges and the indicated internal maxima. \hfill$\square$
\newpage
\topic{An all-order comparison.}
For the singleton problem the size floor in \eqref{M} can be omitted and the argument can be made much shorter. We retain $Q_p^-$ from this appendix.
\topic{The singleton formula.}
Here is a short proof, including equality, of the singleton formula (for the value see \cite[Theorem 3.4]{DG}). Allow sizes $s_i\ge0$ and put
\[
 L_p(n)=\min_{s_1+\cdots+s_p=n}\sum_i f(s_i).
\]
For every $p\ge1$ and $n\ge0$, the minimum number of missing edges of a $Q_p^-$-free graph is $L_p(n)$, with equality precisely for the complete joins of maximum matchings with optimal sizes. As before, isolated vertices count towards the sizes. The constructions work by capacity. Since $f$ is discretely convex, balanced sizes attain the minimum. In particular $L_p(n)=0$ for $n\le2p$ and
\[
 L_p(n)=2(n-2p)+L_p(n-2p)\quad(n\ge2p),
\]
by $f(s+2)=f(s)+2s$.

For the converse take a densest $2p$-point subgraph $H$ of a $Q_p^-$-free graph with $n>2p$. Every outside point $x$ misses at least two points of $H$. Otherwise the missing edges of $H+x$ must form a matching. A vertex incident with two missing edges could be deleted to leave a denser $2p$-point graph than $H$. Thus $H+x$ would contain $Q_p^-$ by pairing up its nonedges. Induction on $n$ proves the bound. In equality $H$ is complete and all outsiders miss exactly two points of $H$.

Group outsiders by their missing pair $e$, writing $C_e$ for the group and $c_e$ for its size. Each $C_e$ induces a matching, since a path of length two together with $H-e$ gives the forbidden graph, with the centre as singleton. Here $H-e$ means removal of the two vertices of $e$. If distinct pairs $e,e'$ meet in $a$, there is no edge from $C_e$ to $C_{e'}$, since its ends together with $H-a$ would give the forbidden graph.
Put $w_a=\sum_{e\ni a}c_e$ and $X=\sum_{\{e,e'\}:|e\cap e'|=1}c_ec_{e'}$. Missing edges among outsiders therefore number at least
\[
 \sum_e f(c_e)+X
 \ \ge\ \tfrac12\sum_{a\in H}f(w_a)+X/2
 \ \ge\ L_p(n-2p)+X/2.
\]
For the first inequality use $2f(s)=s^2-2s+(s\bmod 2)$, $\sum_a w_a^2=2\sum_e c_e^2+2X$ and $\sum_a(w_a\bmod 2)\le2\sum_e(c_e\bmod 2)$. For the last, balance the $2p$ weights of sum $2(n-2p)$. Equality forces $X=0$, so the nonempty groups are indexed by disjoint pairs. Extend them to a partition of $H$ into pairs, using empty groups as needed. The parts $C_e\cup e$ now induce maximum matchings and all cross edges are present, by equality in the counting bound. Their sizes must be optimal. \hfill$\square$

For $n\ge8p$ any minimizing vector has all sizes at least eight. Otherwise some size is at most seven and another is at least nine. Transferring a point from the latter to the former strictly decreases the sum by the slopes of $f$. Thus the formula with a size floor agrees with the unrestricted formula in this range.
\newpage
\section{A matching obstruction verified in Lean}
The following weaker bound uses only the matching construction for both parities. It gives a short link between a graph-theoretic obstruction and a numerical statement about a permanent threshold. This appendix describes the formal statement so that the distinction from the stronger bound in Section 1 is explicit.

\topic{A lower bound independent of Theorem B.}
For every $K\ge236$,
\[
 n_0(K)\ \ge\ \left\lfloor\frac{r(r-42)}{14}\right\rfloor+1
 \ >\ \frac{(K+51)(K-33)}{56}\ >\ \frac{K^2}{56}.
\]
Indeed put $n_-=\lfloor rp/14\rfloor-2r$. Since $r\ge144$, we have
$r^2-154r+1568\ge128$, hence $n_-\ge8p$. Use the balanced $p$-part construction of Section 2, with a maximum matching in every part, for either parity. It avoids $F_K$ by the capacity argument there. At $n=n_-$ its excess over $E(n)$ is at least
\[
 \frac n2\left(1-\frac{14n}{rp}\right)-\frac{5p}{8}-\frac nr-1 .
\]
Here balancing costs at most $p/8$, the matchings contribute at least $(n-p)/2$, and $E(n)\le T_r(n)+n/r+1$. The first term is at least $14n/p>r-(28r+14)/p>r-32$. Since $n/r\le p/14$, the excess exceeds $17r/56-93/4>0$. Thus $n_0(K)\ge n_-+1$. Use $2r\ge K+51$ for the displayed polynomial bounds. \hfill$\square$

\topic{The formal interface.}
For $n\ge0$ let $X(n)=2\bigl(\binom n2-\ex(n,F)\bigr)$. The proof uses only
\[
 X(|V(G)|)\le \sum_{v\in V(G)}\bigl(|V(G)|-1-\deg_G(v)\bigr)
\]
for every finite $F$-free graph $G$, and a specified equality from some order $N$ onwards. In \texttt{Tuza.Bridge.quadratic\_obstruction} the sequence is integer indexed and may be extended arbitrarily at negative orders for $N\ge0$. The specified equality is $X(n)=B_r(n-\eta)-2$, where $B_r(s)=2(\binom s2-T_r(s))$ for $s\ge0$, and $\eta=K\bmod 2$.

\topic{Construction and scope.}
The forbidden graph is an arbitrary graph with a designated set of $K+25$ vertices whose missing edges form a matching. In Section 2 take $A\cup Z$. The formal construction makes each balanced part out of pairs and a possible singleton, proves the order and exact missing count, and rules out an embedding. It then proves the inequality on $N$ for $K\ge236$. Applying this to the concrete graph, interpreting $X$ through the usual extremal number and establishing eventual equality use the paper. Neither the friendship graph improvement of Section 1 nor the large-order upper bound follows from this formal statement.

\newpage
\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}
\bibitem{CH} Y. Caro and A. Hansberg. New approach to the $k$-independence number of a graph. \emph{Electron. J. Combin.} 20 (2013), P33. \href{https://doi.org/10.37236/2646}{doi:10.37236/2646}.
\bibitem{CY} Y. Caro and R. Yuster. A Caro--Wei bound for $k$-independence. \href{https://arxiv.org/abs/2612.41282}{arXiv:2612.41282} (2026).
\bibitem{CFS} C. R. J. Clapham, A. Flockhart and J. Sheehan. Graphs without four-cycles. \emph{J. Graph Theory} 13 (1989), 29--47. \href{https://doi.org/10.1002/jgt.3190130107}{doi:10.1002/jgt.3190130107}.
\bibitem{DG} D. N. Desai and V. Gupta. Minimum spectral radius of graphs of fixed order and dissociation number and its connection to Tur\'an problems. \href{https://arxiv.org/abs/2510.26169}{arXiv:2510.26169} (2025).
\bibitem{ES} P. Erd\H{o}s and M. Simonovits. An extremal graph problem. \emph{Acta Math. Acad. Sci. Hungar.} 22 (1971), 275--282. \href{https://www.renyi.hu/~p_erdos/1971-01.pdf}{Full text}.
\bibitem{Fur} Z. F\"uredi. A proof of the stability of extremal graphs, Simonovits' stability from Szemer\'edi's regularity. \href{https://arxiv.org/abs/1501.03129}{arXiv:1501.03129} (2015).
\bibitem{FS} Z. F\"uredi and M. Simonovits. The history of degenerate (bipartite) extremal graph problems. \href{https://arxiv.org/abs/1306.5167}{arXiv:1306.5167} (2013).
\bibitem{Gupta} V. Gupta. \emph{Problems in Spectral and Extremal Graph Theory}. Ph.D. dissertation, University of Delaware, 2025. \href{https://udspace.udel.edu/server/api/core/bitstreams/7485b6a3-c863-4be0-961f-4deb919310ed/content}{University repository}.
\bibitem{Kogan} S. Kogan. New results on $k$-independence of graphs. \emph{Electron. J. Combin.} 24 (2017), P2.15.
\bibitem{LPZ} M. Lu, Y. Pan and H. Zhang. A counterexample to Tuza's saturation conjecture. \href{https://arxiv.org/abs/2612.41430}{arXiv:2612.41430} (2026).
\bibitem{Nik} V. Nikiforov. Stability for large forbidden subgraphs. \href{https://arxiv.org/abs/0707.2563}{arXiv:0707.2563} (2007).
\bibitem{Song} X. Song. Five subsequential limits in highly connected counterexamples to Tuza's saturation conjecture. \href{https://hexagonmath.org/2612.10079v1}{Hexagon 2612.10079v1} (2026). \href{https://doi.org/10.5281/zenodo.25705320}{doi:10.5281/zenodo.25705320}.
\bibitem{Xu} C. Xu. Approximating Tur\'an numbers by balanced product graphs. \href{https://arxiv.org/abs/2611.40283}{arXiv:2611.40283} (2026).
\end{thebibliography}
\endgroup
\end{document}